\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{659a6e04d6053d2b1833d46b1d490f02ec96f447786229897889c510e4389c52}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\absp}[2]{\lvert #1\rvert_{#2}}
\newcommand{\len}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\##1}
\newcommand{\nint}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\Dg}[1]{D_b(#1)}
\newcommand{\Ds}[1]{D_b^{\circ}(#1)}
\newcommand{\hypS}{\textup{(S)}}
\newcommand{\lend}{x^-}
\newcommand{\rend}{x^+}
\DeclareMathOperator{\occ}{occ}
\DeclareMathOperator{\rnd}{round}
\DeclareMathOperator{\hit}{hit}
\DeclareMathOperator{\Bad}{Bad}
\DeclareMathOperator{\rate}{rate}

\title{Near-linear word counts in every long digit window\\ of almost all powers}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Near-linear word counts in long digit windows of almost all powers}

\hypersetup{
  hypertexnames=false,
  pdftitle={Near-linear word counts in every long digit window of almost all powers},
  pdfauthor={Yifeng Li},
  pdfsubject={Assume the p-adic Subspace Theorem for rational linear forms in dimension at least two (S). Let a, b >= 2 be multiplicatively independent integers and t >= 1 an integer. There is a set E of natural density one such that, for every nonempty base-b word w and every delta, epsilon > 0, all sufficiently large n in E have at least n\textasciicircum(1-epsilon) overlapping occurrences of w in each factor of length at least delta n of the base-b expansion of t a\textasciicircum n after its terminal zeros are removed. The same lower bound holds in the full expansion. Using (S), we adapt the residue-count method of Davis and OpenAI to moving digit windows. A separate dynamical argument shows, for arrays on the circle along whose rows and columns multiplication by two multiplicatively independent integers acts, that near-linear counts away from finite subgroups give near-linear counts in every open arc in all but a vanishing proportion of rows. Every numbered statement of this paper is formalised in Lean 4.},
  pdfkeywords={digits of powers, prescribed words, multiplicative independence, p-adic Subspace Theorem, natural density, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Assume the $p$-adic Subspace Theorem for rational linear forms in dimension at least two \hypS.
Let $a,b\ge2$ be multiplicatively independent integers and $t\ge1$ an integer. There is a set $E$
of natural density one such that, for every nonempty base-$b$ word $w$ and every
$\delta,\varepsilon>0$, all sufficiently large $n\in E$ have at least $n^{1-\varepsilon}$
overlapping occurrences of $w$ in each factor of length at least $\delta n$ of the base-$b$
expansion of $ta^n$ after its terminal zeros are removed. The same lower bound holds in the full
expansion. Using \hypS, we adapt the residue-count method of Davis and OpenAI to moving digit
windows. A separate dynamical argument shows, for arrays on the circle along whose rows and columns
multiplication by two multiplicatively independent integers acts, that near-linear counts away from
finite subgroups give near-linear counts in every open arc in all but a vanishing proportion of
rows. Every numbered statement of this paper is
formalised in Lean~4.
\end{abstract}

\keywords{digits of powers, prescribed words, multiplicative independence, $p$-adic Subspace
Theorem, natural density, formal verification}

\section{Introduction}\label{sec:intro}

Erd\H{o}s conjectured that for every integer $k>8$ the power $2^k$ is not a sum of distinct powers
of $3$ \cite[Problem~1, p.~67]{Erdos1979}. Lagarias conjectures more generally that for positive integers $p$ and $q$ such that the numbers $p^iq^j$
($i,j\ge0$) are pairwise distinct, every finite string of base-$q$ digits occurs in the base-$q$
expansion of $p^n$ for every sufficiently large $n$ \cite[Conjecture~E, p.~7]{Lagarias2009}.

In the following theorem $\Dg N$ and $\Ds N$ are the base-$b$ expansions of $N$ with and without
its terminal zeros, and $\occ(w,V)$ counts the occurrences of $w$ in $V$, overlapping ones included
(\cref{def:words}); \hypS{} is the $p$-adic Subspace Theorem for
rational linear forms in dimension at least two (\cref{def:subspace}).

\begin{theorem}[Near-linear word counts in every long digit window of almost all powers]\label{thm:words}
Let $a,b\ge2$ and $t\ge1$ be integers.
\begin{enumerate}
\item Assume \hypS. If $a$ and $b$ are multiplicatively independent, there is a set $E\subseteq\N$
of natural density one with the following property. For every nonempty word $w$ with all letters in
$\{0,\dots,b-1\}$ and all real numbers $\delta,\varepsilon>0$ there is $n_1\in\N$ such that for
every $n\in E$ with $n\ge n_1$ every factor $V$ of $\Ds{ta^n}$ with $\len V\ge\delta n$ satisfies
$\occ(w,V)\ge n^{1-\varepsilon}$, and there is $n_2\in\N$ such that every $n\in E$ with $n\ge n_2$
satisfies $\occ(w,\Dg{ta^n})\ge n^{1-\varepsilon}$.
\item If $a$ and $b$ are not multiplicatively independent, there is $C\in\N$ such that for every
$n\in\N$ the word $\Ds{ta^n}$ has length at most $C$, and $\occ(w,\Dg{ta^n})\le C$ for every
word $w$ of natural numbers with at least one nonzero letter.
\end{enumerate}
\end{theorem}

Under \hypS{} one set $E\subseteq\N$ of natural density one serves all triples $(a,b,t)$ at once: for all
multiplicatively independent integers $a,b\ge2$, every integer $t\ge1$, every nonempty word $w$
over $\{0,\dots,b-1\}$ and all $\delta,\varepsilon>0$, the two conclusions of (a) hold with this
$E$; in particular, for fixed $a$ and $b$ one set serves every $t$. This follows from (a) by
\cref{lem:diagonal} below.

For $t=1$ and $\delta=1$, part (a) gives under \hypS{} for all multiplicatively independent integers
$p,q\ge2$ a set $E\subseteq\N$ of natural density one such that for every nonempty word $w$ over
$\{0,\dots,q-1\}$ and every real $\varepsilon>0$ the inequality $\occ(w,D_q(p^n))\ge
n^{1-\varepsilon}$ holds for all large $n\in E$. For $p=2$, $q=3$, $w=(2)$ and $\varepsilon=1/2$
it gives a set $E$ of natural density one such that $2$ is a digit of the ternary expansion of
$2^n$ for all large $n\in E$, while the conjectures of Erd\H{o}s and Lagarias above concern every
sufficiently large exponent.
Lagarias proves that for every $X\ge2$ the number of $n\le X$ for which the ternary expansion of
$2^n$ omits the digit $2$ is at most $2X^{\log_32}$; this is the case $\lambda=1$ of his bound for
the $3$-adic expansions of $\lambda2^n$ \cite[Theorem~1.4, p.~4]{Lagarias2009}.

Let $a,b\ge2$ and $t\ge1$ be integers and put $\alpha_{a,b}=\log_ba-\min_{p\mid b}v_p(a)/v_p(b)$,
the minimum over the primes $p$ dividing $b$, with $v_p$ the exponent of $p$. For every real
$\delta>\alpha_{a,b}$, every word $w$ and every real $\varepsilon$, no large $n\in\N$ is
$(w,\delta,\varepsilon)$-exceptional for $(a,b,t)$ in the sense of \cref{def:words}, that is, for
all large $n$ every factor $V$ of $\Ds{ta^n}$ with $\len V\ge\delta n$ satisfies
$\occ(w,V)\ge n^{1-\varepsilon}$; in particular this holds for every real $\delta>\log_ba$. For
every real $\delta<\alpha_{a,b}$, on the other hand, $\delta n\le\len{\Ds{ta^n}}$ for all large $n$.
If moreover $a^x=b^y$ with $x,y\in\N$ and $x\ge1$, then $C=\max_{0\le l<x}\len{\Ds{ta^l}}$ satisfies
$\len{\Ds{ta^n}}\le C$ and $\occ(w,\Dg{ta^n})\le C$ for every $n\in\N$ and every word $w$ with a
nonzero letter, and every $C'\in\N$ with $\len{\Ds{ta^n}}\le C'$ for all $n\in\N$ satisfies
$C\le C'$.

\paragraph{Conventions.} The natural numbers $\N$ contain $0$, and natural numbers are compared
with real numbers through the inclusion $\N\subset\R$. For $x\ge0$ and $y\in\R$, $x^y$ is the real
power, with $0^y=0$ for $y\ne0$ and $0^0=1$; a quotient of real numbers with denominator $0$ is
$0$; $\log$ is the natural logarithm and $\log_bx=\log x/\log b$; for $a,b\in\N$,
$a\tm b=\max(a-b,0)$. A word is a finite list of natural numbers, its letters are indexed from $0$,
and $\len V$ is the length of $V$.

\begin{definition}\label{def:words}
Let $b\ge2$. For $N>0$ let $\Dg N=(r_{s-1},\dots,r_0)$ be the base-$b$ expansion of $N$, most
significant digit first, so that $N=\sum_{i<s}r_ib^i$, $0\le r_i<b$ and $r_{s-1}\ne0$, and set
$\Dg0=()$. Let $\Ds N$ be the list obtained from $\Dg N$ by deleting its terminal zeros, that is,
the longest final segment consisting of zeros. A \emph{factor} of a word $D$ is a word $V$ with
$D=UVU'$ for some words $U,U'$, possibly empty. For words $w$ and $V$,
\[
\occ(w,V)=\card\{i\in\N: i<(\len V+1)\tm\len w,\ (V_i,V_{i+1},\dots,V_{i+\len w-1})=w\}.
\]
Natural numbers
$a,b$ are \emph{multiplicatively independent} if $a^x=b^y$ with $x,y\in\N$ implies $x=y=0$. A set
$E\subseteq\N$ has \emph{natural density one} if $\card(E\cap[1,m])/m\to1$ as $m\to\infty$. For
$a,t\in\N$, a word $w$ and $\delta,\varepsilon\in\R$, a number $n\in\N$ is
\emph{$(w,\delta,\varepsilon)$-exceptional for $(a,b,t)$} if some factor $V$ of $\Ds{ta^n}$
satisfies $\delta n\le\len V$ and $\occ(w,V)<n^{1-\varepsilon}$. If $N\ge1$ and $k$ is the number
of terminal zeros of $\Dg N$, then $b^k\mid N$, $b^{k+1}\nmid N$ and $\len{\Ds N}+k=\len{\Dg N}$.
\end{definition}

\paragraph{Earlier counts.} Fuchs proves that for $a,q\ge2$ with $\log_aq$ irrational and every
digital block with a nonzero digit the mean over $n\le N$ of the number of its occurrences in the
base-$q$ expansion of $a^n$ is $\gg\log N$ \cite[Theorem~2 and Corollary~2, p.~479]{Fuchs2002},
and conjectures that it is asymptotic to $N\log a/(2q^{s+1}\log q)$ for a block of length $s+1$
\cite[Conjecture~1]{Fuchs2002}. Kaneko and Stoll prove, for a prime $p$, an integer $m\ge2$ that
is not a power of $p$ and a nonempty base-$p$ word $w$, that the number of occurrences of $w$ in
the base-$p$ expansion of $m^n$ divided by $\log n$ has a positive limit superior, bounded below in
terms of the self-overlaps of $w$ \cite[Theorem~2, p.~4]{KanekoStoll2018}. De Faria and Tresser
prove that for $1<p<q$ with $\log_qp$ irrational the base-$q$ expansion of $p^n$ contains the digit
$0$ for all $n$ in a set of asymptotic density one \cite[Corollary~1, p.~11]{DeFariaTresser2013},
and conjecture that for products of primes from a set allowable for $q$ every block of $\ell$
digits occurs in the base-$q$ expansion with asymptotic proportion $q^{-\ell}$
\cite[Conjecture~3, p.~18]{DeFariaTresser2013}. Kadyrov proves, for products
$A\prod_ig_i^{v_i}$ with $b,g_1,\dots,g_l\ge2$ jointly multiplicatively independent and $l\ge4$, that
for every positive sequence $\eta_H\to0$ the counts of every word of length $k$ in their base-$b$
expansions exceed $\eta_HH$ outside $o(H^l)$ exponent vectors $v\in\{0,\dots,H-1\}^l$, uniformly in
the integer $A\ge1$ \cite[Theorem~1.6 and (1.8), p.~6]{Kadyrov2026}. Equivalently, as he states, a
linear lower bound $c_0H$ holds for all large $H$ outside an arbitrarily small fixed proportion of
the exponent vectors, uniformly in $A$ \cite[p.~6]{Kadyrov2026}. \Cref{thm:words} concerns a single generator and
a fixed multiplier $t$, gives the smaller lower bound $n^{1-\varepsilon}$, and holds simultaneously
in all factors of length at least $\delta n$.

\paragraph{Outline of the proof.} \Cref{sec:windows} reads a hit of the power array of
\cref{sec:transfer} in an arc as an occurrence of a word at the corresponding height, so that few
occurrences in a long factor force few hits in a rectangle of the array. Two theorems control these
hits. The first, \cref{thm:transfer}, passes from the tests $\nint{qz}\ge\eta_q$, one for each
finite subgroup of $\T$, to every arc, in all but a vanishing proportion of rows, for arrays with
the relations of multiplication by $c$ along the rows and by $b$ across the heights; it does not
assume \hypS. Its proof records the logarithmic growth exponent $\rate_{L_n}(N)$ of a count $N$,
takes a limit law of the rows, and applies \cref{prop:stationary} to the closed set of points of
full exponent. \Cref{cor:arcs} adds uniformity over the arcs of length at least $\ell$, and the remark
after it gives the converse of \cref{thm:transfer}.

The second, \cref{thm:residues}, counts for an integer $A\ge1$ the heights $h$ with
$\nint{Ac^jb^{-h}}\ge(4b^2c^2)^{-1}$ in a moving rectangle of rows $J\le j<J+m$ and heights
$H\le h<H+L$ with $\lambda_-m\le L\le\lambda_+m$. The estimate is uniform over all positive integer multipliers $A$ and all $J$, $H$, $L$ for which the
rectangle is regular in the sense of \cref{def:regular}; regularity excludes a rational centre that
passes both approximation tests at two heights further apart than $\delta_mm$, for a sequence
$\delta_m\to0$ fixed in advance. Through \eqref{eq:power-array} it gives the hypothesis of
\cref{thm:transfer} for power arrays (\cref{prop:power-tests}). \Cref{sec:regions,sec:time,sec:scales} prove
\cref{thm:residues}, with \hypS{} entering through \cref{prop:fixed-time}. \Cref{sec:windows} applies the two
theorems to powers and removes terminal zeros by writing a power of $a$ as a power of $b$ times a
number not divisible by a prime $p\mid b$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib, in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0232}{\texttt{B0232}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:words,thm:residues,thm:transfer}
are the results \texttt{R0630}, \texttt{R0631} and \texttt{R0632}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0103/lean}{\texttt{papers/P0103/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations.

\section{Circle arrays}\label{sec:transfer}

Let $\T=\R/\Z$ and let $\pi\colon\R\to\T$ be the quotient map. For $z\in\T$ let
$\nint z=\inf\{\abs x: x\in\R,\ \pi(x)=z\}$, and for $x\in\R$ let $\rnd x$ be the integer
nearest to $x$, halves rounded upwards, and $\nint x=\abs{x-\rnd x}$; for $n\in\N$ and
$q\in\Z$, $nz$ and $qz$ are the multiples of $z$ in the additive group $\T$. A \emph{circle
array} $(R,L,x)$ consists of maps $R,L\colon\N\to\N$ and $x\colon\N^3\to\T$, written $(n,r,h)\mapsto x_n(r,h)$; row $r$ of the array
at time $n$ is $(x_n(r,h))_{h<L_n}$. For $U\subseteq\T$, $n,r\in\N$ and $e\in\R$ let
\[
\hit_n(U,r)=\card\{h\in\N: h<L_n,\ x_n(r,h)\in U\},\qquad
\Bad_n(U,e)=\frac{\card\{r\in\N: r<R_n,\ \hit_n(U,r)<L_n^{1-e}\}}{R_n},
\]
the proportion of rows with fewer than $L_n^{1-e}$ hits in $U$.
The arrays to which \cref{thm:transfer} is applied come from powers: for $b,c,u\in\N$ the
\emph{power array} of $u$ is the family of points $x_u(j,h)=\pi(uc^j/b^h)\in\T$, $j,h\in\N$. For all
$j,h,q\in\N$,
\begin{equation}\tag{P}\label{eq:power-array}
x_u(j+1,h)=c\,x_u(j,h),\qquad \nint{q\,x_u(j,h)}=\nint{qu\,c^jb^{-h}},\qquad
x_u(j,h)=b\,x_u(j,h+1)\ \text{if }b\ge2.
\end{equation}

\begin{theorem}\label{thm:transfer}
Let $b,c\ge2$ be multiplicatively independent integers and let $(R,L,x)$ be a circle array with
$R_n\to\infty$ and $L_n\to\infty$ such that for all $n,r,h\in\N$
\[
x_n(r+1,h)=c\,x_n(r,h)\quad\text{if } r+1<R_n\text{ and }h<L_n,\qquad
x_n(r,h)=b\,x_n(r,h+1)\quad\text{if } r<R_n\text{ and }h+1<L_n .
\]
Suppose that for every integer $q\ge1$ there is a real number $\eta_q>0$ such that for every real
$e>0$
\[
\Bad_n\bigl(\{z\in\T:\eta_q\le\nint{qz}\},e\bigr)\to0\qquad(n\to\infty).
\]
Then for all real numbers $u<v$ and every real $e>0$, $\Bad_n(\pi((u,v)),e)\to0$ as $n\to\infty$.
\end{theorem}

\begin{corollary}\label{cor:arcs}
Let $b,c$ and a circle array $(R,L,x)$ satisfy all hypotheses of \cref{thm:transfer}. Then for all
real $\ell>0$ and $e>0$
\[
\frac{\card\{r\in\N:r<R_n,\ \exists\,u,v\in\R\text{ with }\ell\le v-u\text{ and }
\hit_n(\pi((u,v)),r)<L_n^{1-e}\}}{R_n}\to0\qquad(n\to\infty).
\]
\end{corollary}

\begin{proof}
Fix an integer $M>2/\ell$. If $\ell\le v-u$, put $s_0=u-\fl u\in[0,1)$ and $k=\fl{Ms_0}+1\le M$; then
$k/M>s_0$ and $(k+1)/M\le s_0+2/M<s_0+v-u$, so $\fl u+(k/M,(k+1)/M)\subseteq(u,v)$ and
$\pi((k/M,(k+1)/M))\subseteq\pi((u,v))$. A row counted above therefore has fewer than
$L_n^{1-e}$ hits in one of the $M+1$ arcs $\pi((k/M,(k+1)/M))$, $0\le k\le M$, and the proportion
is at most $\sum_{k\le M}\Bad_n(\pi((k/M,(k+1)/M)),e)$, which tends to $0$ by \cref{thm:transfer}.
\end{proof}

Conversely, if a circle array has $\Bad_n(\pi((u,v)),e)\to0$ for all real $u<v$ and $e>0$, the
inclusion $\pi((\eta/q,(1-\eta)/q))\subseteq\{z\in\T:\eta\le\nint{qz}\}$ gives
$\Bad_n(\{z\in\T:\eta\le\nint{qz}\},e)\to0$ for every real $\eta\in(0,1/2)$, integer $q\ge1$ and
real $e>0$; so under the other hypotheses of \cref{thm:transfer} its hypothesis is equivalent to its
conclusion.

\section{Stationary closed families and logarithmic transfer}\label{sec:circle}


This section proves \cref{prop:stationary} on random closed subsets of the circle, and then
\cref{thm:transfer}.

Throughout, $(\Omega,\mathcal F,P)$ is a probability space and \emph{almost surely} refers to $P$.
A map $S\colon\Omega\to\Omega$ is \emph{measure preserving} if it is measurable and
$P(S^{-1}E)=P(E)$ for $E\in\mathcal F$; so is every $S^j$, and preimages of events of probability
one have probability one. On $\T$ we use the metric $(x,y)\mapsto\nint{x-y}$, for which
$\nint{\pi(s)-\pi(t)}\le\abs{s-t}$, and the Haar probability measure $\lambda$, the image under $\pi$
of Lebesgue measure on any interval $(t,t+1]$. For $X\subseteq\T$ and $n\in\N$ let
$nX=\{nx:x\in X\}$, and let $X'$ be the derived set of $X$, the closed set of points every
neighbourhood of which contains a point of $X$ other than itself. A \emph{family} is a map
$\omega\mapsto K_\omega$ from $\Omega$ to the subsets of $\T$; it is \emph{closed} if every
$K_\omega$ is closed, and \emph{hit measurable} if $\{\omega:K_\omega\cap F\ne\varnothing\}\in\mathcal F$
for every closed $F\subseteq\T$.

\begin{proposition}[Stationary closed families]\label{prop:stationary}
Let $b,c\ge2$ be multiplicatively independent integers, let $T\colon\Omega\to\Omega$ be measure
preserving, and let $K$ be a hit-measurable closed family. Suppose that almost surely
$bK_\omega\subseteq K_\omega$, $cK_\omega\subseteq K_{T\omega}$ and $K_\omega$ is infinite. Then
$K_\omega=\T$ almost surely.
\end{proposition}

Furstenberg proves that the orbit of an irrational point under a non-lacunary semigroup of
integers is dense in $\T$ by showing that minimal invariant sets are finite, through their
difference sets \cite[Part~IV, Proposition~IV.2 and Theorem~IV.1, p.~48]{Furstenberg1967}; Lagarias
records a conjecture of Furstenberg that, for integers $p$ and $q$ that are not powers of the same integer,
every finite pattern of base-$pq$ digits occurs in the base-$pq$ expansion of $p^n$ for all large $n$ \cite[Conjecture~2$'$, p.~25]{Lagarias2009}. Hochman proves
that for multiplicatively independent $a,b\ge2$ and every non-atomic ergodic probability measure
invariant under $x\mapsto ax$ almost every point has a dense orbit under $x\mapsto bx$
\cite[Theorem~1.2]{Hochman2026}. Kadyrov proves what he calls the circle case of Hochman's theorem,
for multiplicatively independent integers $A,B\ge2$ and the orbit closures $\overline{\{B^jx:j\ge0\}}$ with $x$ distributed by a measure invariant
under multiplication by $A$, through difference sets, powers of $A$ and $B$ that fix $1/q$, and
translated $q$-point grids \cite[\S5.1, Lemma~5.1, pp.~13--14]{Kadyrov2026}; he applies it to weak
limits of averaged point masses \cite[\S5.2, pp.~14--15]{Kadyrov2026}. \Cref{prop:stationary}
takes instead an arbitrary hit-measurable stationary family of closed sets with both forward
inclusions.

\begin{proof}
Almost surely the three hypotheses hold at $T^j\omega$ for every $j\in\N$.

\emph{Step (measurable operations).} Let $X,Y$ be hit-measurable closed families. For closed
$R\subseteq\T^2$ the event $\{\omega:(X_\omega\times Y_\omega)\cap R\ne\varnothing\}$ is measurable:
with $\beta_k(r)$ the closed ball of radius $1/(k+1)$ about $\pi(r)$, it is the intersection over
$k$ of the unions, over rational $r,s$ with $(\beta_k(r)\times\beta_k(s))\cap R\ne\varnothing$, of
the events that $X_\omega$ meets $\beta_k(r)$ and $Y_\omega$ meets $\beta_k(s)$, by rational
approximation and compactness. Through the relations $x=y\in F$, $x-\tau=y$ with $x\in F$, and
$x-y\in F$, the closed families $X_\omega\cap Y_\omega$, $\{x\in X_\omega:x-\tau\in Y_\omega\}$ for
fixed $\tau\in\T$, and $X_\omega-Y_\omega=\{x-y:x\in X_\omega,\ y\in Y_\omega\}$ are hit
measurable. So is $X'$, since for $F\ne\varnothing$, by compactness, $X'_\omega$ meets $F$ if and
only if for each $k$ some $i$ and $x,y\in X_\omega$ satisfy $1/(i+1)\le\nint{x-y}\le1/(k+1)$ and
$\inf_{z\in F}\nint{x-z}\le1/(k+1)$. Constant families, the family equal to $X$ on an event and to $Y$ off it, and
the intersection of a decreasing sequence of hit-measurable closed families are hit measurable,
and $\{\omega:X_\omega\cap U\ne\varnothing\}$ is measurable for open $U$, a countable union of
closed sets.

\emph{Step (minimal families).} Let $A,B\in\N$, let $S\colon\Omega\to\Omega$ be measure
preserving and let $K^1$ be a family. Call a family $M$ \emph{admissible} if it is hit measurable,
every $M_\omega$ is closed and nonempty, and almost surely $M_\omega\subseteq K^1_\omega$,
$BM_\omega\subseteq M_\omega$ and $AM_\omega\subseteq M_{S\omega}$. If $K^1$ is admissible, there is
an admissible $M$ such that every admissible $N$ with $N_\omega\subseteq M_\omega$ almost surely
satisfies $M_\omega\subseteq N_\omega$ almost surely.

Fix an injection $e\colon\Q^2\to\N$ and, for $i=(r,s)\in\Q^2$, let $\beta_i$ be the closed ball of
radius $s$ about $\pi(r)$. For a hit-measurable family $M$ put
\[
H(M)=\sum_{i\in\Q^2}2^{-e(i)}\,P(M_\omega\cap\beta_i\ne\varnothing)\le2 .
\]
If $M_\omega\subseteq N_\omega$ almost surely, then $H(M)\le H(N)$ term by term. If moreover $M$ is
closed and $H(N)\le H(M)$, then the terms agree, so almost surely, for every $i$, $N_\omega$ meets
$\beta_i$ only if $M_\omega$ does; as every $x\notin M_\omega$ lies in some $\beta_i$ missing
$M_\omega$ (a rational centre within $r_0/3$ of $x$ and a rational radius in $(r_0/3,r_0/2)$, where
the ball of radius $r_0$ about $x$ misses $M_\omega$), $N_\omega\subseteq M_\omega$ almost surely.
Call this the comparison of weights.

For admissible $M,N$ write $M\prec N$ if $N_\omega\subseteq M_\omega$ almost surely; this relation is
transitive. Every chain $\mathcal C$ for $\prec$ has an upper bound: $K^1$ if $\mathcal C$ is
empty, and otherwise an admissible $L$ with $L_\omega\subseteq N_\omega$ almost surely for every
$N\in\mathcal C$, a common almost sure subfamily, which we now construct. Let
$\sigma=\inf_{N\in\mathcal C}H(N)$ and $M_k\in\mathcal C$ with $H(M_k)<\sigma+1/(k+1)$ for $k\in\N$.
Any two $M_k$ are comparable almost surely, so almost surely all are pairwise comparable, and then
$G_k(\omega)=M_0(\omega)\cap\dots\cap M_k(\omega)$ contains some $M_i(\omega)$ and is nonempty. The
families $G_k$ are closed and hit measurable by the first step, so the event $E$ that every
$G_k(\omega)$ is nonempty is measurable, and it has probability one. Let
$L_\omega=\bigcap_kG_k(\omega)$ for $\omega\in E$ and $L_\omega=M_0(\omega)$ otherwise. Then $L$ is
admissible: it is hit measurable by the first step, closed, nonempty by compactness, almost surely
contained in $M_0(\omega)\subseteq K^1_\omega$, and almost surely $\omega,S\omega\in E$ and every
$M_k$ satisfies both inclusions, which therefore pass to $L$. Let $N\in\mathcal C$. If
$M_k\subseteq N$ almost surely for some $k$, then $L\subseteq N$ almost surely. Otherwise
$N\subseteq M_k$ almost surely for every $k$, as $\mathcal C$ is a chain, so $N\subseteq L$ almost
surely, and $H(L)\le H(M_k)<\sigma+1/(k+1)$ for all $k$ gives $H(L)\le\sigma\le H(N)$; the
comparison of weights, applied to $N$ and $L$, gives $L\subseteq N$ almost surely. By Zorn's lemma
for transitive relations there is an admissible $M$ such that $M\prec M'$ implies $M'\prec M$ for
every admissible $M'$, which is the assertion.

\emph{Step (small elements).} Let $A,B\ge2$ be multiplicatively independent integers, let
$S\colon\Omega\to\Omega$ be measure preserving and let $D$ be a hit-measurable closed family such
that almost surely $BD_\omega\subseteq D_\omega$, $AD_\omega\subseteq D_{S\omega}$ and
$0\in D'_\omega$. Then $D_\omega=\T$ almost surely.

Let $I\subseteq\T$ be open and nonempty, and $N_I=\{x\in\T:B^nx\notin I\text{ for all }n\in\N\}$.
This set is closed, $N_I\subseteq B^{-1}N_I$ and $N_I\cap I=\varnothing$. Multiplication by $B$
preserves $\lambda$, so $B^{-1}N_I$ and $N_I$ differ by a null set, and it is ergodic, so
$\lambda(N_I)\in\{0,1\}$; $\lambda(I)>0$ excludes $1$, thus $\lambda(N_I)=0$. For $s\in\{1,-1\}$
the set $\Phi_s=\{\phi\in[-1,0]:\pi(sB^\phi/4)\in N_I\}$ is compact and contained in the image of
$Z_s=\{t\in[1/(4B),1/4]:\pi(st)\in N_I\}$ under $t\mapsto\log_B(4t)$. Since
$Z_1\subseteq\pi^{-1}(N_I)\cap(0,1]$ and $Z_{-1}\subseteq-(\pi^{-1}(N_I)\cap(-1,0])$, the set $Z_s$
is Lebesgue null, and so is its image under a map differentiable on it. Hence
$G_I=\pi(\Phi_1\cup\Phi_{-1})$ is closed and $\lambda(G_I)=0$, because $\pi^{-1}(G_I)$ is a
countable union of integer translates of a null set. If $y\in\R$, $1/(4B)\le\abs y\le1/4$ and
$\pi(y)\in N_I$, then $\phi=\log_B(4\abs y)\in[-1,0]$ and $B^\phi/4=\abs y$, so
$\pi(\log_B(4\abs y))\in G_I$. The number $\alpha=\log_BA$ is irrational: $\alpha>0$, and
$\alpha=u/v$ with integers $u,v\ge1$ would give $A^v=B^u$.

\emph{Step (rotations).} Let $\alpha\in\R$ be irrational, let $G\subseteq\T$ be closed with
$\lambda(G)=0$ and let $\eta>0$. There is $J_0$ with
$\card\{j<J:\gamma+j\pi(\alpha)\in G\}\le\eta J$ for all $\gamma\in\T$ and $J\ge\max(J_0,1)$.
First, for continuous $f\colon\T\to\mathbb C$ the averages $J^{-1}\sum_{j<J}f(\gamma+j\pi(\alpha))$
tend to $\int f\,d\lambda$ uniformly in $\gamma$: for $e_k(x)=e^{2\pi ikx}$ and $k\ne0$ the average
is $e_k(\gamma)(z^J-1)/(J(z-1))$ with $z=e_k(\pi(\alpha))\ne1$ and $\int e_k\,d\lambda=0$, the
constant $e_0$ has average and integral $1$, and the span of all $e_k$, $k\in\Z$, is uniformly dense. Then take an open $O\supseteq G$ with $\lambda(O)<\eta/2$ and a
continuous $f\colon\T\to[0,1]$ equal to $1$ on $G$ and to $0$ off $O$; the count is at most
$\sum_{j<J}f(\gamma+j\pi(\alpha))\le J(\int f\,d\lambda+\eta/2)\le\eta J$ for large $J$.

Almost surely the three hypotheses on $D$ hold at $S^j\omega$ for every $j\in\N$; fix such an
$\omega$ and $J\in\N$. As $0\in D'_\omega$, there is $z\in D_\omega\setminus\{0\}$ with
$\nint z<1/(4A^J)$; let $\zeta\in\R$ with $\pi(\zeta)=z$ and $\abs\zeta=\nint z$. By induction,
$\pi(A^j\zeta)\in D_{S^j\omega}$ for every $j$, and $D_{S^j\omega}$ is closed under multiplication
by $B$. Let $j<J$ with $D_{S^j\omega}\cap I=\varnothing$. As $0<A^j\abs\zeta<1/4$, the least
$n\in\N$ with $B^nA^j\abs\zeta\ge1/(4B)$ also satisfies $B^nA^j\abs\zeta<1/4$. For $y=B^nA^j\zeta$
every $B^m\pi(y)$ lies in $D_{S^j\omega}$, hence not in $I$, so $\pi(y)\in N_I$ and
$\pi(\log_B(4\abs y))\in G_I$. Since $\log_B(4\abs y)=n+j\alpha+\log_B(4\abs\zeta)$, the phase
$\gamma=\pi(\log_B(4\abs\zeta))$, which depends on $J$ and $\omega$ but not on $j$, satisfies
$\gamma+j\pi(\alpha)\in G_I$. Therefore
\[
\card\{j<J:D_{S^j\omega}\cap I=\varnothing\}\le\card\{j<J:\gamma+j\pi(\alpha)\in G_I\}.
\]
The event $E_I=\{\omega:D_\omega\cap I=\varnothing\}$ is measurable by the first step. Given
$\eta>0$, take $J_0$ from the step on rotations for $\alpha$ and $G_I$, and $J=\max(J_0,1)$. Then
almost surely $\sum_{j<J}1_{E_I}(S^j\omega)\le\eta J$, and integrating, with
$P(S^{-j}E_I)=P(E_I)$, gives $J\,P(E_I)\le\eta J$. Hence $P(E_I)=0$, and almost surely $D_\omega$
meets every arc $\pi((r,s))$ with rational $r<s$. Every open ball contains such an arc, so the
closed set $D_\omega$ is dense and equals $\T$.

\emph{Step (translated grids).} Let $q\ge2$ be coprime to $bc$. Almost surely there is $m\in\T$
with $m-\pi(k/q)\in K_\omega$ for every $k\in\N$.

Let $\nu=\varphi(q)\ge1$, $B=b^\nu$, $A=c^\nu$ and $S=T^\nu$. Then $A,B\ge2$ are multiplicatively
independent, since $A^x=B^y$ gives $c^{\nu x}=b^{\nu y}$; $S$ is measure preserving; and
$A\equiv B\equiv1\pmod q$ by Euler's theorem, so that $A\tau=B\tau=\tau$ for $\tau=\pi(k/q)$.
Iterating the hypotheses along $\omega,T\omega,\dots,T^{\nu-1}\omega$, almost surely
$BK_\omega\subseteq K_\omega$, $AK_\omega\subseteq K_{S\omega}$ and $K_\omega$ is infinite, and the
same holds at $S\omega$.

If $n\ge1$ and $nX\subseteq Y$ for sets $X,Y\subseteq\T$, then $nX'\subseteq Y'$: for $x\in X'$,
points $y\in X\setminus\{x\}$ with $\nint{x-y}<1/n$ near $x$ give points $ny\in Y$ near $nx$, and
$ny\ne nx$, as $y-x=\pi(\zeta)$ with $0<\abs\zeta<1/n$.

The event $\{\omega:K'_\omega\ne\varnothing\}$ is measurable by the first step and contains every
$\omega$ with $K_\omega$ infinite. Let $K^1_\omega=K'_\omega$ on this event and $K^1_\omega=\T$ off
it. By the first step, the preceding paragraphs and the inclusion for derived sets with $n=B$ and
$n=A$, the family $K^1$ is admissible for $A,B,S$ and $K^1$ itself, and the step on minimal
families gives an admissible $M$ as there; almost surely $M_\omega\subseteq K'_\omega$. Let
$D_\omega=M_\omega-K_\omega$, a hit-measurable closed family by the first step. Almost surely
$BD_\omega\subseteq D_\omega$ and $AD_\omega\subseteq D_{S\omega}$, as multiplication by $B$ and by
$A$ is additive, and $0\in D'_\omega$: for $m\in M_\omega\subseteq K'_\omega$ and a neighbourhood
$U$ of $0$, the neighbourhood $m-U$ of $m$ contains some $y\in K_\omega$ with $y\ne m$, and
$m-y\in D_\omega\cap U$ is nonzero. By the step on small elements, $D_\omega=\T$ almost surely.

Fix $k\in\N$, let $\tau=\pi(k/q)$, and let $g$ be the event that
$\{x\in M_\omega:x-\tau\in K_\omega\}$ is nonempty, measurable by the first step. Almost surely
$\tau\in D_\omega$, say $\tau=m-y$ with $m\in M_\omega$ and $y\in K_\omega$, so that
$m-\tau\in K_\omega$; hence $\omega\in g$ and $S\omega\in g$ almost surely. Let
$M^\tau_\omega=\{x\in M_\omega:x-\tau\in K_\omega\}$ for $\omega\in g$ and $M^\tau_\omega=M_\omega$
otherwise. This family is admissible and almost surely contained in $M$: it is hit measurable,
closed and nonempty, and for $x\in M^\tau_\omega$ almost surely $Bx\in M_\omega$,
$Ax\in M_{S\omega}$, $Bx-\tau=B(x-\tau)\in K_\omega$ and $Ax-\tau=A(x-\tau)\in K_{S\omega}$. By the
choice of $M$, $M_\omega\subseteq M^\tau_\omega$ almost surely, that is, $m-\tau\in K_\omega$ for
every $m\in M_\omega$. Intersecting these events over $k\in\N$ and choosing any $m\in M_\omega$
proves the step.

\emph{Conclusion.} For $n\in\N$ the integer $q_n=bc(n+1)+1\ge2$ is coprime to $bc$, so almost
surely, for every $n$, there is $m_n\in\T$ with $m_n-\pi(k/q_n)\in K_\omega$ for all $k\in\N$. Fix
such an $\omega$, $x\in\T$ and $r>0$, and choose $n$ with $1/(n+1)<r$. Let $t\in[0,1)$ with
$\pi(t)=m_n-x$ and $k=\fl{tq_n}$. Then $0\le t-k/q_n<1/q_n\le1/(n+1)$, so
$\nint{m_n-\pi(k/q_n)-x}<r$. Thus $K_\omega$ is dense and, being closed, equal to $\T$.
\end{proof}

The proof of \cref{thm:transfer} records the exponent of each count: for $L,N\in\N$ let
$\rate_L(N)=\min\bigl(1,\log(1+N)/\log L\bigr)$ if $L\ge2$ and $\rate_L(N)=0$ if $L\le1$; it lies
in $[0,1]$ and is nondecreasing in $N$.

\begin{proof}[Proof of \cref{thm:transfer}]
\emph{Step (reduction).} Fix $\eta_q$ for $q\ge1$ as in the hypothesis, let $u<v$, $e>0$ and $I=\pi((u,v))$.
As $L_n^{1-e}\le L_n^{1-\min(e,1)}$ for every $n$, also when $L_n=0$,
$0\le\Bad_n(I,e)\le\Bad_n(I,\min(e,1))$, and we may assume $e\le1$. Suppose that
$\Bad_n(I,e)\not\to0$; as $R_n\to\infty$, there are $\beta>0$ and a strictly increasing sequence
$(n'_k)$ with $\Bad_{n'_k}(I,e)\ge\beta$ and $R_{n'_k}\ge1$ for all $k$.

\emph{Step (encoding of rows).} Let $\mathcal U=\Q^2\sqcup\N$. For $p=(p_1,p_2)\in\Q^2$ let
$I_p=\pi((p_1,p_2))$, for $i\in\N$ let $F_i=\{y\in\T:\eta_{i+1}\le\nint{(i+1)y}\}$ (closed), and
write $G_U=I_p$ if $U=p$ and $G_U=F_i$ if $U=i$. Let $\Xi=[0,1]^{\N\times\mathcal U}$ with the
product topology, a compact metrisable space, and let $S\colon\Xi\to\Xi$ be the continuous shift
$(S\xi)(k,U)=\xi(k+1,U)$. For $n,r\in\N$ let $\xi_{n,r}\in\Xi$ be given by
\[
\xi_{n,r}(k,U)=\rate_{L_n}\bigl(\hit_n(G_U,r+k)\bigr)\quad\text{if }r+k<R_n,\qquad
\xi_{n,r}(k,U)=0\quad\text{otherwise},
\]
so that $S\xi_{n,r}=\xi_{n,r+1}$. Counts compare through their rates: if $L\ge2$, $K\ge1$ and
$1+N\le K(1+N')$, then $\rate_L(N)\le\rate_L(N')+\log K/\log L$, as
$\log(1+N)\le\log K+\log(1+N')$. Let $\nu_n=R_n^{-1}\sum_{r<R_n}\delta_{\xi_{n,r}}$ for $R_n\ge1$. The Borel probability measures on $\Xi$ form a
compact metrisable space for weak convergence, so $\nu_{n_k}\to\mu$ weakly for a subsequence
$n_k=n'_{\psi(k)}$ and a probability measure $\mu$. By the portmanteau inequality
$\limsup_k\nu_{n_k}(C)\le\mu(C)$ for closed $C$; hence (W1) if $a\le\nu_{n_k}(C)$ for all large
$k$, then $a\le\mu(C)$, and (W2) if for every $\delta>0$ eventually $\nu_{n_k}(C)\ge1-\delta$, in
particular if eventually $\xi_{n_k,r}\in C$ for all $r<R_{n_k}$, then $\mu(C)=1$.

\emph{Step (invariance).} For bounded continuous $f\colon\Xi\to\R$ the difference telescopes:
\[
\Bigl\lvert\int f\circ S\,d\nu_n-\int f\,d\nu_n\Bigr\rvert
=\frac{\abs{f(\xi_{n,R_n})-f(\xi_{n,0})}}{R_n}\le\frac{2\sup\abs f}{R_n}.
\]
Letting $n=n_k\to\infty$ gives $\int f\circ S\,d\mu=\int f\,d\mu$. These integrals determine a
finite Borel measure on a metrisable space, so $S_*\mu=\mu$.

\emph{Step (limit law).} Write $\xi(U)=\xi(0,U)$. We show that $\mu$-almost every $\xi$ satisfies:
\textup{(L1)} $\xi(p'')\le\xi(p')$ whenever $bI_{p''}\subseteq I_{p'}$;
\textup{(L2)} $\xi(p'')\le\xi(1,p')$ whenever $cI_{p''}\subseteq I_{p'}$;
\textup{(L3)} for $i\in\N$ and finite $s\subseteq\Q^2$ with $F_i\subseteq\bigcup_{p\in s}I_p$,
either $\xi(i)=0$ or $\xi(i)\le\xi(p)$ for some $p\in s$;
\textup{(L4)} $\xi(i)=1$ for every $i\in\N$.
The conditions are countably many, so each may be proved separately: for every $m\in\N$ a closed
relaxation with slack $1/(m+1)$ has $\mu$-measure one by (W2), and we intersect over $m$. Let
$n=n_k$ with $k$ so large that $L_n\ge2$, and write $N_U(r)=\hit_n(G_U,r)$.

For (L1) let $r<R_n$. If $h\ge1$ is a hit of $I_{p''}$ in row $r$, then
$x_n(r,h-1)=b\,x_n(r,h)\in I_{p'}$, so $h\mapsto h-1$ injects the hits other than $h=0$ into those
of $I_{p'}$. Thus $1+N_{p''}(r)\le2(1+N_{p'}(r))$, and once $\log2\le\log L_n/(m+1)$ the
comparison with $K=2$ puts every $\xi_{n,r}$ into the closed set
$\{\xi(p'')\le\xi(p')+1/(m+1)\}$. For (L2) let $r+1<R_n$; the identity $x_n(r+1,h)=c\,x_n(r,h)$
sends hits of $I_{p''}$ in row $r$ to hits of $I_{p'}$ in row $r+1$, so
$\xi_{n,r}(p'')\le\xi_{n,r}(1,p')$ by monotonicity of the rate, in all rows but the last, a
proportion at least $1-1/R_n\ge1-\delta$ for large $k$. For (L3), $N_i(r)\le\sum_{p\in s}N_p(r)$.
If $s=\varnothing$, then $N_i(r)=0$ and $\xi_{n,r}(i)=0$. Otherwise let $p\in s$ maximise
$N_p(r)$; then $1+N_i(r)\le\card s\,(1+N_p(r))$, and once $\log\card s\le\log L_n/(m+1)$ the
comparison with $K=\card s$ gives $\xi_{n,r}(i)\le\xi_{n,r}(p)+1/(m+1)$. So every $\xi_{n,r}$ lies
in the closed set
\[
C_m=\{\xi(i)\le1/(m+1)\}\cup\textstyle\bigcup_{p\in s}\{\xi(i)\le\xi(p)+1/(m+1)\}.
\]
If $\xi\in\bigcap_mC_m$, $\xi(i)>0$ and $\xi(i)>\xi(p)$ for all $p\in s$, choose $m$ with
$1/(m+1)$ below $\xi(i)$ and below the finitely many positive numbers $\xi(i)-\xi(p)$; then
$\xi\notin C_m$, a contradiction. For (L4) apply the hypothesis with $q=i+1$ and exponent
$1/(m+1)$: the proportion of rows $r<R_n$ with $N_i(r)<L_n^{1-1/(m+1)}$ tends to $0$. In every
other row $\xi_{n,r}(i)\ge1-1/(m+1)$. By (W2) almost
surely $\xi(i)\ge1-1/(m+1)$ for all $m$, and $\xi(i)\le1$ gives $\xi(i)=1$.

\emph{Step (full growth).} For $\xi\in\Xi$ let
$K_\xi=\T\setminus\bigcup\{I_p:p\in\Q^2,\ \xi(p)<1\}$, a closed set. For closed $F\subseteq\T$, by
compactness $K_\xi\cap F=\varnothing$ if and only if $F\subseteq\bigcup_{p\in s}I_p$ for a finite
$s\subseteq\Q^2$ with $\xi(p)<1$ on $s$; so $\{\xi:K_\xi\cap F\ne\varnothing\}$ is the complement
of a countable union of measurable sets, the measurability required in \cref{prop:stationary}. If
$n\ge1$ and $nx\in I_{p'}$, write $x=\pi(\sigma)$ and $n\sigma=t'+j$ with $p'_1<t'<p'_2$, $j\in\Z$, put
$\delta=\min(t'-p'_1,p'_2-t')$ and choose rationals $\sigma-\delta/n<p''_1<\sigma<p''_2<\sigma+\delta/n$; then
$x\in I_{p''}$ and $nI_{p''}\subseteq I_{p'}$.

Now let $\xi$ satisfy (L1) to (L4). If $x\in K_\xi$ and $bx\in I_{p'}$ with $\xi(p')<1$, this
gives $p''$ with $x\in I_{p''}$ and, by (L1), $\xi(p'')<1$, which contradicts $x\in K_\xi$. Thus
$bK_\xi\subseteq K_\xi$, and in the same way (L2) and $(S\xi)(0,p')=\xi(1,p')$ give
$cK_\xi\subseteq K_{S\xi}$. Each $F_i$ meets $K_\xi$: otherwise some finite $s$ with $\xi(p)<1$ on
$s$ covers $F_i$, and (L3) gives $\xi(i)=0$ or $\xi(i)<1$, contrary to (L4). Suppose that $K_\xi$
is finite. For $x\in K_\xi$ the points $b^jx$, $j\in\N$, lie in $K_\xi$, so $b^lx=b^{l'}x$ for some
$l<l'$ and $(b^{l'}-b^l)x=0$; the product $Q\ge1$ of these numbers over $x\in K_\xi$ (with $Q=1$ if
$K_\xi=\varnothing$) satisfies $Qx=0$ for all $x\in K_\xi$. Every $y\in F_{Q-1}$ has
$\nint{Qy}\ge\eta_Q>0$, so $Qy\ne0$, whereas $F_{Q-1}$ meets $K_\xi$. Hence $K_\xi$ is infinite.
\Cref{prop:stationary}, applied to $(\Xi,\mu)$, the measure-preserving $S$ and $(K_\xi)$, gives
$K_\xi=\T$ for $\mu$-almost every $\xi$.

\emph{Step (closing).} Choose rationals $a_0,b_0$ with $u<a_0<b_0<v$ and put
$p_0=(a_0,b_0)$, so that $I_{p_0}\subseteq I$, and $C=\{\xi:\xi(p_0)\le1-e/2\}$, a closed set. Let
$k$ be so large that $L=L_{n_k}\ge2$ and $\log2\le(e/2)\log L$. If $r<R_{n_k}$ and
$\hit_{n_k}(I,r)<L^{1-e}$, then $N=\hit_{n_k}(I_{p_0},r)\le\hit_{n_k}(I,r)<L^{1-e}$; as $e\le1$,
$L^{1-e}\ge1$, so $1+N\le2L^{1-e}$ and $\log(1+N)\le\log2+(1-e)\log L\le(1-e/2)\log L$, that is,
$\xi_{n_k,r}(p_0)\le1-e/2$. Therefore $\nu_{n_k}(C)\ge\Bad_{n_k}(I,e)\ge\beta$, and (W1) gives
$\mu(C)\ge\beta>0$. On the other hand, for almost every $\xi$ the point
$\pi((a_0+b_0)/2)\in I_{p_0}$ lies in $K_\xi=\T$, so $\xi(p_0)=1>1-e/2$; thus $\mu(C)=0$, a
contradiction.
\end{proof}

\section{Rational intervals and the fixed-time estimate}\label{sec:regions}


For $b,c\in\N$ put $\rho=(4b^2c^2)^{-1}$ and $\kappa=4bc$.

\begin{definition}\label{def:regular}
Let $b,c,A,L,j\in\N$ and $H\in\Z$. The \emph{residue count} of row $j$ is
\[
F_j=F_j(b,c,A,H,L)=\card\{h\in\Z: H\le h<H+L,\ \rho\le\nint{Ac^jb^{-h}}\}.
\]
Let moreover $J,m\in\N$ and $\delta\in\R$. The quadruple $(A,J,H,L)$ is \emph{$\delta$-regular at
$m$} if for every $j\in\N$ with $J\le j\le J+m$, every $\xi\in\Q$ and all integers $h_1<h_2$ with
$H-1\le h_1$ and $h_2\le H+L$ the following holds: if for both $h\in\{h_1,h_2\}$
\[
\xi c^jb^{-h}\in\Z\qquad\text{and}\qquad\abs{A-\xi}\,c^jb^{-h}\le1/\kappa,
\]
then $h_2-h_1\le\delta m$.
\end{definition}

\begin{definition}\label{def:subspace}
\emph{Hypothesis} \hypS{}, the $p$-adic Subspace Theorem for rational linear forms in dimension at
least two, is the following statement. Let $S$ be a finite set of primes and $k\ge2$,
and for each $v\in S\cup\{\infty\}$ let $L_{v,0},\dots,L_{v,k-1}$ be linearly independent linear
forms in $k$ variables with rational coefficients. Then for every real $\varepsilon>0$ there is a
finite set $\mathcal W$ of proper linear subspaces of $\Q^k$ such that every $z\in\Z^k$ with
\[
\prod_{v\in S\cup\{\infty\}}\ \prod_{i<k}\absp{L_{v,i}(z)}v\le\Bigl(\max_{i<k}\abs{z_i}\Bigr)^{-\varepsilon}
\]
lies in some $U\in\mathcal W$.\footnote{Here $\absp x\infty=\abs x$, and for a prime $p$ and
$x\in\Q$, $\absp xp=p^{-v_p(x)}$ with $v_p$ the $p$-adic valuation if $x\ne0$ and $\absp0p=0$,
so that $\absp pp=1/p$. The set $S$ may be empty, and $z=0$ is included, with $0^{-\varepsilon}=0$.}
\end{definition}

Schlickewei states the $p$-adic Subspace Theorem for number fields and nonzero vectors
\cite[\S2, Theorem~2.1, p.~268]{Schlickewei1977}, and Bilu states it for integer vectors and
linear forms with algebraic coefficients \cite[Theorem~2.3, p.~4]{Bilu2008}.

\begin{theorem}\label{thm:residues}
Assume \hypS. Let $b,c\ge2$ be multiplicatively independent integers, let $0<\lambda_-\le\lambda_+$,
$\varepsilon>0$ and $\eta>0$ be real numbers, and let $(\delta_m)_{m\in\N}$ be a sequence of real
numbers with $\delta_m\to0$. Then there is $m_0\in\N$ such that for every $m\ge m_0$ and all
$A,J,L\in\N$ and $H\in\Z$ with $A\ge1$, $\lambda_-m\le L\le\lambda_+m$ and $(A,J,H,L)$
$\delta_m$-regular at $m$,
\[
\card\{j\in\N: J\le j<J+m,\ F_j(b,c,A,H,L)<m^{1-\varepsilon}\}\le\eta m .
\]
\end{theorem}
Under the same hypotheses the conclusion of \cref{thm:residues} holds with $F_j(b,c,A,H,L)$
replaced by $\card\{h\in\Z:H\le h<H+L,\ 1/(b+1)\le\nint{Ac^jb^{-h}}\}$.

The proof is in \cref{sec:scales}. It adapts the rational intervals, the fixed-time
inequality, the bounds at exceptional times and the logarithmic summation of Davis and OpenAI
\cite[\S\S2--5]{DavisBases}, and handles in addition the two boundaries of a moving window, with
the centres $0$ and $A$, and the contribution of a single long clipped interval; \cref{sec:finish}
adapts their removal of terminal zeros \cite[\S6]{DavisBases}. Their theorem on the digit changes
of $c^n$ \cite[theorem before \S1]{DavisBases} rests on estimates for the initial range
$1\le h\le m$, that is $F_j=F_j(b,c,A,1,m)$: assuming that a prime divisor of $b$ does not divide $c$ and that $b\nmid Ac^j$ for
all $j\ge0$, they state $m^{-1}\sum_{j<m}\log(m/F_j)=o(\log m)$ uniformly in $A$
\cite[\S1]{DavisBases} and $\sum_{j<m}1/F_j\ll_{b,c,\varepsilon}m^{\varepsilon}$
\cite[equation~(2)]{DavisReciprocals}; \cref{thm:residues} assumes instead the regularity of a
moving rectangle.

Throughout, $b,c\ge2$ and $A$ are natural numbers, $\theta=\log_bc$, and $P$ is the set of primes
dividing $bc$. For $n,p\in\N$ let $v_p(n)$ be the exponent of $p$ in $n$ ($0$ unless $p$ is a prime
factor of $n$), and put
\[
w_p=v_p(b)\log_bp,\qquad q_p=v_p(c)\log_cp .
\]
For a prime $p$ and $\xi\in\Q$ let $v_p(\xi)$ be the $p$-adic valuation, with $v_p(0)=0$, and
$\alpha_p(\xi)=-v_p(\xi)\log_bp$, so that $\absp\xi p=b^{\alpha_p(\xi)}$ for $\xi\ne0$. A rational
$\xi$ is \emph{$P$-integral} if $v_p(\xi)\ge0$ for every prime $p\notin P$. The \emph{region} of $\xi$ is the set of $(x,y)\in\R^2$ with
\[
\kappa\abs{A-\xi}\,b^{x+y}\le1\qquad\text{and, if }\xi\ne0,\qquad
\alpha_p(\xi)\le w_px+q_py\quad(p\in P).
\]
For $\xi\in\Q$ and $y\in\R$ put, with $\log_b0=0$ and the maximum over the prime divisors of $b$,
\[
\lend(\xi,y)=\max_{p\mid b}\frac{\alpha_p(\xi)-q_py}{w_p},\quad
\rend(\xi,y)=-\log_b\bigl(\kappa\abs{A-\xi}\bigr)-y,\quad
d_p(\xi,y)=w_p\lend(\xi,y)+q_py-\alpha_p(\xi)\quad(p\in P).
\]
The rational $\xi$ is \emph{valid} at $y$ if $\xi=0$ or $\alpha_p(\xi)\le q_py$ for every $p\in P$
with $p\nmid b$. It has a \emph{full section} at $y$ if $\lend(\xi,y)\le\rend(\xi,y)$ together with
the latter inequalities, including when $\xi=0$. For $u,v\in\R$ the \emph{clipped endpoints} are
$\lend_u(\xi,y)=u$ if $\xi=0$, $\lend_u(\xi,y)=\max(u,\lend(\xi,y))$ otherwise, and
$\rend_v(\xi,y)=v$ if $\xi=A$, $\rend_v(\xi,y)=\min(v,\rend(\xi,y))$ otherwise. The \emph{clipped
length} $\ell_{u,v}(\xi,y)$ is $\max(0,\rend_v(\xi,y)-\lend_u(\xi,y))$ if $\xi$ is $P$-integral and
valid at $y$, and $0$ otherwise. The rational $\xi$ is \emph{interior} for $(u,v)$ at $y$ if it is
$P$-integral and valid at $y$, $\xi\ne0$, $\xi\ne A$ and $u\le\lend(\xi,y)\le\rend(\xi,y)\le v$.
Finally $B=1+\sum_{p\mid b}q_p/w_p$.

\begin{lemma}[Regions and their sections]\label{lem:geometry}
Let $b,c\ge2$ and $A$ be natural numbers.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every finite set $S\subset\N$ containing the prime divisors of $b$,
$\sum_{p\in S}w_p=1$. Moreover $w_p\ge0$ for $p\ge1$, $w_p>0$ for every prime divisor $p$ of $b$,
and $w_p=0$ if $p$ is not a prime divisor of $b$. The same holds for $q_p$ and $c$.
\item If $b$ and $c$ are multiplicatively independent, then $q_p\ne w_p$ for every prime divisor
$p$ of $b$.
\item Every nonzero $P$-integral $z\in\Q$ satisfies $1\le\abs z\prod_{p\in P}\absp zp$.
\item If $\xi,\xi'\in\Q$ are $P$-integral and $(x,y)$ lies in the regions of both, then
$\xi=\xi'$.
\item If $\xi\in\Q$ is $P$-integral, $h\in\Z$ and $j\in\N$, then $(-h,j\theta)$ lies in the region
of $\xi$ if and only if $\xi c^jb^{-h}\in\Z$ and $\abs{A-\xi}\,c^jb^{-h}\le1/\kappa$.
\end{enumerate}
\item Let $u,v,y\in\R$ and $\xi\in\Q$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $A\ge1$, then for every $x\in\R$: $u\le x\le v$ and $(x,y)$ lies in the region of $\xi$ if
and only if $\xi$ is valid at $y$ and $\lend_u(\xi,y)\le x\le\rend_v(\xi,y)$.
\item If $A\ge1$, $\xi'\in\Q$, $\xi'\ne\xi$ and $\ell_{u,v}(\xi,y)>0$, $\ell_{u,v}(\xi',y)>0$, then
$\rend_v(\xi,y)<\lend_u(\xi',y)$ or $\rend_v(\xi',y)<\lend_u(\xi,y)$.
\item If $\ell_{u,v}(\xi,y)>0$ and $\xi$ is not interior for $(u,v)$ at $y$, then
$\lend_u(\xi,y)=u$ or $\rend_v(\xi,y)=v$. If $\xi$ is interior for $(u,v)$ at $y$, then
$\lend_u(\xi,y)=\lend(\xi,y)$, $\rend_v(\xi,y)=\rend(\xi,y)$,
$\ell_{u,v}(\xi,y)=\rend(\xi,y)-\lend(\xi,y)$, and $\xi$ has a full section at $y$.
\item If $\xi$ is valid at $y$ and $y\le y'$, then $\xi$ is valid at $y'$.
\item If $\xi$ is valid at $y$ and at $y'$, then
$\abs{\ell_{u,v}(\xi,y)-\ell_{u,v}(\xi,y')}\le B\abs{y-y'}$. For every $y'\in\R$,
$\abs{\rend(\xi,y)-\lend(\xi,y)-\rend(\xi,y')+\lend(\xi,y')}\le B\abs{y-y'}$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Parts (i)--(iii) and (v) are unique factorisation: in (ii), $q_p=w_p$ would give
$b^{v_p(c)}=c^{v_p(b)}$ with $v_p(b)>0$, and in (v), $b^{-h+j\theta}=c^jb^{-h}$ turns the
inequality at $p\in P$ into $v_p(\xi c^jb^{-h})\ge0$. Part (iv) is the product formula: if
$\xi\ne\xi'$, then $z=\xi-\xi'$ has $\absp zp\le b^{w_px+q_py}$ for $p\in P$ by the ultrametric
inequality, a product $b^{x+y}$ of these bounds by (i), and $\abs z\le2b^{-x-y}/\kappa$, so (iii)
gives $1\le2/\kappa<1$.

(b) For $\xi\ne0$ the prime inequalities of the region say that $\xi$ is valid and
$x\ge\lend(\xi,y)$, and for $\xi\ne A$ the real inequality says $x\le\rend(\xi,y)$; the centre $0$
has no prime inequalities, the real inequality holds at the centre $A$, and $0\ne A$. This is (i).
In (ii) a positive clipped length forces $P$-integrality and validity, and otherwise the larger of the two
left clipped endpoints would lie in both regions, against (a)(iv). Parts (iii) and (iv) are
immediate ($q_p\ge0$), and (v) holds as $\lend(\xi,\cdot)$ is a maximum of affine functions of slopes
$-q_p/w_p$, $\rend(\xi,\cdot)$ has slope $-1$ and clipping is $1$-Lipschitz.
\end{proof}

A rectangle $J\le j<J+m$, $H\le h<H+L$ as in \cref{def:regular} is seen in the window
$u=1-H-L$, $v=1-H$, where height $h$ is the cell $[-h,1-h]$. For $\xi\in\Q$ and $j\in\N$ put
$\ell_\xi(j)=\ell_{u,v}(\xi,j\theta)$, for $i\in\N$ and $h\in\Z$ put
$\xi_{i,h}=\rnd(Ac^ib^{-h})\,b^h/c^i$, and let $U$ be the finite set of the $\xi_{i,h}$ with
$J+1\le i\le J+m$ and $H-1\le h\le H+L-1$. For $t\in\R$ let
\[
M_j(t)=L-\sum_{\xi\in U}\max\bigl(0,\ell_\xi(j)-t\bigr).
\]

\begin{lemma}[Rows]\label{lem:rows}
Let $b,c\ge2$, $A\ge1$, $J,m,L\in\N$, $H\in\Z$ and $j\in\N$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $J\le j<J+m$ and $\ell_\xi(j)>0$, then $\xi\in U$.
\item For every finite set $U'\subset\Q$, $\sum_{\xi\in U'}\ell_\xi(j)\le L$.
\item If $L\ge1$ and $J\le j<J+m$, then $M_j(1)\le3F_j+1$, where $F_j=F_j(b,c,A,H,L)$.
\item If $\delta\in\R$, $(A,J,H,L)$ is $\delta$-regular at $m$ and $J\le j\le J+m$, then
$\ell_\xi(j)\le\max(\delta m,0)+2$ for every $\xi\in\Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $I_\xi=[\lend_u(\xi,j\theta),\rend_v(\xi,j\theta)]$; if $\ell_\xi(j)>0$, then $I_\xi$ has length
$\ell_\xi(j)$ and $I_\xi\times\{j\theta\}$ lies in the region of $\xi$ by \cref{lem:geometry}(b)(i).
(a) With $x=\lend_u(\xi,j\theta)$, $h=-\cl x$ and $i=j+1$, the prime inequalities persist from
$(x,j\theta)$ to $(-h,i\theta)$, so $\xi c^ib^{-h}\in\Z$ (\cref{lem:geometry}(a)(v)), and
$\abs{A-\xi}c^ib^{-h}<1/4$, as $c^ib^{-h}<b^{x+j\theta}bc$; hence $\xi=\xi_{i,h}$, and $u\le x\le v$
gives $H-1\le h\le H+L-1$. (b) The positive $I_\xi$ are disjoint subsets of $[u,v]$
by \cref{lem:geometry}(b)(ii). (c) Call $h$ missed if $\nint{Ac^jb^{-h}}<\rho$, counted otherwise. If $H\le h<H+L$ is missed,
then $\xi_{j,h}c^jb^{-h}\in\Z$ and $\kappa\abs{A-\xi_{j,h}}c^jb^{-h}b<\kappa\rho b\le1$ put the
cell $[-h,1-h]$ into $I_{\xi_{j,h}}$, and $\xi_{j,h}\in U$ by (a). As $L\ge1$, every
$x\in[u,v]$ lies in the cell of $h(x)=\min(H+L-1,1-\cl x)\in[H,H+L)$. Now
$M_j(1)=L-\sum_U\ell_\xi(j)+\sum_U\min(1,\ell_\xi(j))$, where only centres with $\ell_\xi(j)>0$
count. Their intervals are disjoint and leave uncovered only parts of counted cells, so
$L-\sum_U\ell_\xi(j)\le F_j$. Adjacent missed cells share a point, hence a centre
(\cref{lem:geometry}(a)(iv)), so the centres of missed cells, one per run of missed heights,
contribute at most $F_j+1$ to $\sum_U\min(1,\ell_\xi(j))$; the other positive intervals lie in
counted cells, by the same uniqueness, and have total length at most $F_j$.
(d) If $\ell_\xi(j)>\max(\delta m,0)+2$, the integers $x_2=\cl{\lend_u(\xi,j\theta)}$ and
$x_1=\fl{\rend_v(\xi,j\theta)}$ satisfy $x_1-x_2>\max(\delta m,0)$, and by \cref{lem:geometry}(a)(v)
both tests of \cref{def:regular} hold at the heights $H-1\le-x_1<-x_2\le H+L$, so regularity gives
$x_1-x_2\le\delta m$, a contradiction.
\end{proof}

\needspace{16\baselineskip}
\begin{proposition}[Fixed-time estimate]\label{prop:fixed-time}
Let $b,c\ge2$ be natural numbers.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For all $A\in\N$, $y\in\R$, $p\in P$ and $\xi\in\Q$ with a full section at $y$,
$d_p(\xi,y)\ge0$.
\item Assume \hypS{} and let $D,K>0$ be real. There is $t_0>0$ such that the following holds for
every real $t\ge t_0$, every $A\in\N$ with $A\ge1$, every $y\in\R$ and every nonempty finite set
$Z\subset\Q$ whose elements $\xi$ are $P$-integral, satisfy $\xi\ne0$ and $\xi\ne A$, have a full
section at $y$ and satisfy $t/K\le \rend(\xi,y)-\lend(\xi,y)$. If
$W=\max_{\xi\in Z}\rend(\xi,y)-\min_{\xi\in Z}\lend(\xi,y)\le Dt$, then
\begin{equation}\tag{I}\label{eq:I}
\sum_{\xi\in Z}\sum_{p\in P}d_p(\xi,y)-\sum_{p\in P}\max_{\xi\in Z}d_p(\xi,y)
\le W-\sum_{\xi\in Z}\bigl(\rend(\xi,y)-\lend(\xi,y)\bigr)+t .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $p\mid b$ this is $w_p\lend(\xi,y)\ge\alpha_p(\xi)-q_py$, the definition of $\lend$; for
$p\nmid b$ it is $q_py\ge\alpha_p(\xi)$, since $w_p=0$.

(b) \emph{Step (bounded relations).} Let $S$ be a finite set of primes, $N\in\N$ and
$\varepsilon>0$, and for $z\in\Z^k$ put $z'=(0,z_0,\dots,z_{k-1})$, indexed from $0$. There is
$E\in\N$ such that for all $k\le N$, $i_\infty\in\{0,\dots,k\}$ and $(i_p)_{p\in S}$ in
$\{0,\dots,k\}$ there is a finite set $F$ of nonzero $e\in\Z^{k+1}$ with $\sum_ie_i=0$ and all
$\abs{e_i}\le E$ such that every $z\in\Z^k$ with
\[
\prod_{i\ne i_\infty}\abs{z'_i-z'_{i_\infty}}\;\prod_{p\in S}\prod_{i\ne i_p}\absp{z'_i-z'_{i_p}}p
<\Bigl(\max_{r<k}\abs{z_r}\Bigr)^{-\varepsilon}
\]
(an empty maximum being $0$) satisfies $\sum_ie_iz'_i=0$ for some $e\in F$. For $k\ge2$ and each
pivot $i_0$ the $k$ forms $z\mapsto z'_i-z'_{i_0}$ ($i\ne i_0$) are linearly independent, so
\hypS{} puts all such $z$ in finitely many proper subspaces, and a nonzero integral form $f$
vanishing on one of them gives $e=(-\sum_rf_r,f_0,\dots,f_{k-1})$. For $k\le1$ no $z$ qualifies
(for $k=1$ and $z_0\ne0$ the left side is $\abs{z_0}\prod_{p\in S}\absp{z_0}p\ge1$), so
$F=\emptyset$; $E$ is the largest $\abs{e_i}$ that occurs, or $0$.

Let $N=\fl{DK}$, let $E$ be given by the step for $S=P$, $N$ and $\varepsilon=1/D$, and put
$t_0=1+K\log_b(E+1)\sum_{p\mid b}w_p^{-1}$, so that $\log_b(E+1)\le w_pt/K$ for $t\ge t_0$ and
every prime $p\mid b$. For $t,A,y,Z$ as in (b) with $W\le Dt$ write $\lend_\xi,\rend_\xi,d_{\xi p}$ for
the values at $y$ and $C_\xi=\log_b(\kappa\abs{A-\xi})$, so that $\rend_\xi=-C_\xi-y$. Suppose that
\eqref{eq:I} fails.

\emph{Defects.} By \cref{lem:geometry}(a)(i),
$(\rend_\xi-\lend_\xi)+\sum_pd_{\xi p}=-C_\xi-\sum_p\alpha_p(\xi)$ for each $\xi$; moreover
$-\min_\xi C_\xi=\max_\xi \rend_\xi+y$, and
$\min_\xi\alpha_p(\xi)\ge w_p\min_\xi \lend_\xi+q_py-\max_\xi d_{\xi p}$ for each $p$. Adding these,
\[
S_*=\sum_\xi C_\xi-\min_\xi C_\xi+\sum_{p\in P}\Bigl(\sum_\xi\alpha_p(\xi)-\min_\xi\alpha_p(\xi)\Bigr)
\le W-\sum_\xi(\rend_\xi-\lend_\xi)-\sum_{\xi,p}d_{\xi p}+\sum_p\max_\xi d_{\xi p}<-t .
\]

\emph{Size.} The sections $[\lend_\xi,\rend_\xi]\times\{y\}$ lie in the regions of their centres
(\cref{lem:geometry}(b)(i) with $u=v=x$ at each point $x$), so they are disjoint (\cref{lem:geometry}(a)(iv)), and
$\card Z\,t/K\le\sum_\xi(\rend_\xi-\lend_\xi)\le W\le Dt$ gives $\card Z\le N$. If $\card Z=1$,
\eqref{eq:I} reads $0\le t$. So $Z=\{\xi_0,\dots,\xi_k\}$ with $1\le k\le N$ and distinct $\xi_i$.

\emph{A small vector.} Let $m_p=\min_iv_p(\xi_i)$ and $u_*=\prod_{p\in P}p^{-m_p}$. The numbers
$z_r=u_*(\xi_{r+1}-\xi_0)$, $r<k$, have nonnegative valuations, so lie in $\Z$, and $z'_i=u_*(\xi_i-\xi_0)$. Let $i_\infty$
minimise $C_{\xi_i}$ and $i_p$ minimise $\alpha_p(\xi_i)$ ($p\in P$). For $i\ne i_\infty$,
$\abs{z'_i-z'_{i_\infty}}\le\abs{u_*}\bigl(\abs{A-\xi_i}+\abs{A-\xi_{i_\infty}}\bigr)
\le2\abs{u_*}\abs{A-\xi_i}\le\abs{u_*}b^{C_{\xi_i}}$, as $\kappa\ge2$; for $i\ne i_p$,
$\absp{z'_i-z'_{i_p}}p\le\absp{u_*}p\max(\absp{\xi_i}p,\absp{\xi_{i_p}}p)=\absp{u_*}pb^{\alpha_p(\xi_i)}$.
Since $\abs{u_*}\prod_{p\in P}\absp{u_*}p=1$, the product in the step is at most $b^{S_*}<b^{-t}$.
By (a), $\alpha_p(\xi_i)\le w_p\lend_{\xi_i}+q_py\le w_p\max_\xi \rend_\xi+q_py$, and $\abs{u_*}$ is the
product of the $b^{\alpha_p(\xi_i)}$ at indices attaining $m_p$, so
$\abs{u_*}\le b^{\max_\xi \rend_\xi+y}$ by \cref{lem:geometry}(a)(i); and
$2\abs{A-\xi_i}\le b^{C_{\xi_i}}\le b^{-y-\min_\xi \lend_\xi}$ since $\min_\xi \lend_\xi\le \rend_{\xi_i}$. Hence $\abs{z_r}\le b^W\le b^{Dt}$, while $z_0\ne0$. Thus
$b^{-t}\le(\max_r\abs{z_r})^{-1/D}$, and the step gives $e\ne0$ with $\sum_ie_i=0$, all
$\abs{e_i}\le E$ and $0=\sum_ie_iz'_i=u_*\sum_ie_i\xi_i$.

\emph{Domination.} Among the $i$ with $e_i\ne0$ choose $j$ with $\lend_{\xi_j}$ largest, and a prime
$p\mid b$ with $\lend_{\xi_j}=(\alpha_p(\xi_j)-q_py)/w_p$. For another such $i$, disjointness gives
$\rend_{\xi_i}<\lend_{\xi_j}$, so $\lend_{\xi_j}-\lend_{\xi_i}>t/K$ and, by
$\alpha_p(\xi_i)\le w_p\lend_{\xi_i}+q_py$, $\alpha_p(\xi_j)-\alpha_p(\xi_i)>w_pt/K\ge\log_b(E+1)$;
as $\absp{e_j}p\abs{e_j}\ge1$ and $\abs{e_j}\le E$,
\[
\absp{e_i\xi_i}p\le b^{\alpha_p(\xi_i)}<b^{\alpha_p(\xi_j)}/(E+1)<\absp{e_j\xi_j}p,
\]
and the ultrametric inequality gives $\sum_ie_i\xi_i\ne0$, a contradiction.
\end{proof}

\section{Exceptional times and truncated mass}\label{sec:time}


Throughout, $b,c\ge2$, the notation is that of \cref{sec:regions}, and for $A\in\N$, $\xi\in\Q$
and $y\in\R$ we write $\lend_\xi(y)=\lend(\xi,y)$, $\rend_\xi(y)=\rend(\xi,y)$ and
$d_{\xi p}(y)=d_p(\xi,y)$.

For a finite set $I$, real numbers $\ell_i$ ($i\in I$) and $L$, the \emph{truncated mass} is
$M(t)=L-\sum_{i\in I}\max(0,\ell_i-t)$, $t\in\R$. For all real $t\le t'$,
\begin{equation}\tag{M}\label{eq:mass}
M(t)=L-\sum_{i\in I}\ell_i+\sum_{i\in I}\min(\ell_i,t),\qquad M(t)\le M(t'),\qquad M(t)\le L,
\end{equation}
and $M(t)=L$ if $\ell_i\le t$ for all $i$. Suppose that $\sum_i\ell_i\le L$ and let
$I'\subseteq I$. Then
\begin{equation}\tag{M1}\label{eq:mass-lower}
\sum_{i\in I'}\min(\ell_i,t)\le M(t),\qquad 0\le M(t),\qquad\min(t,L)\le M(t),\qquad
t\,\card I'\le M(t),
\end{equation}
the first if $\min(\ell_i,t)\ge0$ for all $i$, the others if all $\ell_i\ge0$ and $t\ge0$, the last
if moreover $t\le\ell_i$ for $i\in I'$. If moreover all $\ell_i\ge0$, $L,\tau,t>0$ and $\ell_i\le\tau L$ for
all $i$, then
\begin{equation}\tag{M2}\label{eq:mass-ratio}
t/M(t)\le\max(t/L,\tau).
\end{equation}
For arbitrary $\ell_i$ and $L$ and every $t>0$ with $M(t)>0$,
\begin{equation}\tag{M3}\label{eq:mass-log}
0\le\log M(2t)-\log M(t)\le t\,\card\{i\in I:t<\ell_i\}/M(t),
\end{equation}
and the difference is at most $\log2$ if all $\ell_i\ge0$ and $\sum_i\ell_i\le L$.
All of this follows from $\max(0,\ell_i-t)=\ell_i-\min(\ell_i,t)$ and, in \eqref{eq:mass-lower},
$\sum_i\ell_i\le L$: for \eqref{eq:mass-ratio} with
$t<\tau L$ use $\min(\ell_i,t)\ge\ell_it/(\tau L)$, and for \eqref{eq:mass-log} note that
$\min(\ell_i,2t)-\min(\ell_i,t)$ lies in $[0,t]$, vanishes if $\ell_i\le t$ and is at most
$\min(\ell_i,t)$ if $\ell_i\ge0$, and that $\log x\le x-1$.

For $p\mid b$ put $s_p=q_p/w_p$ and $\lambda_p(\xi,y)=(\alpha_p(\xi)-q_py)/w_p=\alpha_p(\xi)/w_p-s_py$,
so that $\lend_\xi(y)=\max_{p\mid b}\lambda_p(\xi,y)$. As $y$ grows, the left endpoint thus
follows the highest of the lines $\lambda_p(\xi,\cdot)$ of slopes $-s_p$, while the right endpoint
$\rend_\xi(y)$ has slope $-1$; the gap between a section and the next one changes at the rate
$1-s_p$ of the line that carries the left endpoint of the next one, until that line changes at a
crossing time, where two lines of different slopes meet. The \emph{exceptional times} of
$\xi\in\Q$ form the finite set
\[
\mathcal E_\xi=\Bigl\{\frac{\alpha_p(\xi)}{q_p}:p\in P,\ p\nmid b\Bigr\}\cup
\Bigl\{\tau_{pp'}(\xi)=\frac{\alpha_{p'}(\xi)/w_{p'}-\alpha_p(\xi)/w_p}{s_{p'}-s_p}:
p,p'\mid b\text{ prime},\ s_p\ne s_{p'}\Bigr\}.
\]
Put
\[
e_0=\card P+(\card P)^2,\qquad \sigma=\min_{p\mid b}\abs{1-s_p},\qquad
C_0=\sum_{p\in P,\ p\nmid b}\frac1{q_p}+\sum_{(p,p')}\frac{1/w_p+1/w_{p'}}{\abs{s_p-s_{p'}}},
\]
the last sum over the ordered pairs of primes $p,p'$ dividing $b$ with $s_p\ne s_{p'}$.

\begin{lemma}[Exceptions and gaps]\label{lem:gaps}
Let $b,c\ge2$.
\begin{enumerate}
\item $\card\mathcal E_\xi\le e_0$ for every $\xi\in\Q$.
\item If $b,c$ are multiplicatively independent, then $\sigma>0$, and for all $A\in\N$, $\xi\in\Q$
and $y\in\R$ such that $\xi$ has a full section at $y$ there is $e\in\mathcal E_\xi$ with
$\abs{y-e}\le C_0\sum_{p\in P}d_{\xi p}(y)$.
\item Let $A\ge1$, let $\xi_1\ne\xi_2$ be $P$-integral rationals
different from $0$ and $A$, and let $y,w,V,t\in\R$ with $w>0$ and $Bw\le Vt$. Suppose that
for $i=1,2$ the rational $\xi_i$ has a full section at $y$,
$\rend_{\xi_i}(y)-\lend_{\xi_i}(y)>Vt$, and $w\le\abs{y-e}$ for every $e\in\mathcal E_{\xi_i}$. If
$\rend_{\xi_1}(y)<\lend_{\xi_2}(y)$, then $\sigma w\le \lend_{\xi_2}(y)-\rend_{\xi_1}(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\mathcal E_\xi$ is the image of a subset of $P$ and of a subset of $P\times P$.

(b) By \cref{lem:geometry}, $w_p>0$ and $w_p\ne q_p$ for $p\mid b$, so $s_p\ne1$ and $\sigma>0$. Let
$D=\sum_{p\in P}d_{\xi p}(y)$; every defect lies in $[0,D]$ by \cref{prop:fixed-time}(a). If some $p\in P$ does not divide $b$,
then $q_p>0$, $d_{\xi p}(y)=q_py-\alpha_p(\xi)$, and $e=\alpha_p(\xi)/q_p$ has
$\abs{y-e}=d_{\xi p}(y)/q_p\le C_0D$. Otherwise the $q_p$, like the $w_p$, sum to one over the
primes of $b$ (\cref{lem:geometry}), so the $s_p$ are not all equal, as a common value would be
$1$. For $p,p'\mid b$ with $s_p\ne s_{p'}$ we have $\lend_\xi-\lambda_p(\xi,\cdot)=d_{\xi p}/w_p$ and
$\lambda_{p'}(\xi,\cdot)-\lambda_p(\xi,\cdot)=(s_{p'}-s_p)(\tau_{pp'}(\xi)-\cdot)$, so
$\abs{s_{p'}-s_p}\abs{\tau_{pp'}(\xi)-y}=\abs{d_{\xi p}(y)/w_p-d_{\xi p'}(y)/w_{p'}}
\le(1/w_p+1/w_{p'})D$, and $e=\tau_{pp'}(\xi)$ has $\abs{y-e}\le C_0D$.

(c) Let $\abs{\tau-y}\le w$. Both sections stay full at $\tau$: their lengths are $B$-Lipschitz in
time (\cref{lem:geometry}), so at least $Vt-Bw\ge0$, and the times $\alpha_p(\xi_i)/q_p$, $p\nmid b$,
are at most $y$ by validity, hence at most $y-w$. Choose $p\mid b$ with
$\lend_{\xi_2}(y)=\lambda_p(\xi_2,y)$. As every $\tau_{pp'}(\xi_2)$ is at distance at least $w$ from $y$, $\lend_{\xi_2}(\tau)=\lambda_p(\xi_2,\tau)$, and as $\rend_{\xi_1}(\tau)+\tau$ is constant,
$f=\lend_{\xi_2}-\rend_{\xi_1}$ satisfies $f(\tau)=f(y)+(1-s_p)(\tau-y)$. If $f$ vanished at some
$\tau$ between $y$ and the point $\tau^*=y\pm w$ with $(1-s_p)(\tau^*-y)=-\abs{1-s_p}w$, then
$x=\rend_{\xi_1}(\tau)=\lend_{\xi_2}(\tau)$ would put $(x,\tau)$ in the regions of both centres,
against $\xi_1\ne\xi_2$ (\cref{lem:geometry}). As $f(y)>0$, we get $f(y)>\abs{1-s_p}w\ge\sigma w$.
\end{proof}

For $A\ge1$, $J,m,L\in\N$ and $H\in\Z$ let $U$, $u=1-H-L$, $v=1-H$, $\ell_\xi(j)$ and $M_j$ be
those of \cref{lem:rows}, and put $y_n=(J+n)\theta$, $\ell_n(\xi)=\ell_\xi(J+n)$ and
$\mathcal M_n=M_{J+n}$; then $\ell_n(\xi)\ge0$ and $\sum_{\xi\in U}\ell_n(\xi)\le L$
(\cref{lem:rows}). For real $t,V,w$ and a condition $\mathcal A$ on centres let
\[
Z_n(V;\mathcal A)=\frac{t\,\card\{\xi\in U:Vt<\ell_n(\xi),\ \mathcal A(\xi)\}}{\mathcal M_n(t)},
\]
let $Z_n(V)$ be $Z_n(V;\mathcal A)$ for the void condition, and let $\mathrm{Near}(w)$ be the
condition that $\abs{y_n-e}<w$ for some $e\in\mathcal E_\xi$.

\begin{proposition}[Two uniform bounds]\label{prop:averages}
Let $b,c\ge2$ and let $\lambda>0$ and $\gamma>0$ be real numbers.
\begin{enumerate}
\item There is $\eta_0>0$ such that for every $\eta\in(0,\eta_0]$ there are $t_2\ge1$ and
$m_2\in\N$ with $\sum_{n<m}Z_n\bigl(1;\mathrm{Near}((C_0+1)\eta t)\bigr)\le\gamma m$ for every
$m\ge m_2$, all $A,J,L\in\N$ and $H\in\Z$ with $A\ge1$ and $1\le L\le\lambda m$, and every
$t\ge t_2$.
\item If $b,c$ are multiplicatively independent, there are $V_*\ge1$, $t_1\ge1$ and $m_1\in\N$
with $\sum_{n<m}Z_n(V_*)\le\gamma m+5\sum_{n<m}t/\mathcal M_n(t)$ for every $m\ge m_1$, all
$A,J,L,H$ as in (a), and every $t$ with $t_1\le t\le L$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $g(V)=\log(1+V/4)$.

\emph{Step (first valid rows).} Let $I$ be a finite set, $m,k\in\N$ with $k\ge1$, and
$L,t,V,\beta\in\R$ with $0<t\le L$, $V\ge1$, $\beta\ge0$ and $\beta k\le Vt/4$. For $n\in\N$ let
$\ell_n(i)\ge0$ ($i\in I$) with $\sum_i\ell_n(i)\le L$, and let $\mathcal M_n$ be the function $M$
of \eqref{eq:mass} for the lengths $\ell_n(i)$. Let ``$i$ is valid at $n$'' be a condition that
holds if $\ell_n(i)>0$, persists to $n'\ge n$, and gives
$\abs{\ell_n(i)-\ell_{n'}(i)}\le\beta\abs{n-n'}$ if $i$ is valid at $n$ and $n'$. Call $i$
\emph{recent} at $n$ if $n<k$ or $i$ is not valid at $n-k$. We claim
\[
\sum_{n<m}\frac{t\,\card\{i:Vt<\ell_n(i),\ i\text{ recent at }n\}}{\mathcal M_n(t)}
\le\frac{2m\beta k/t+k(\log L-\log(t/2))}{g(V)}.
\]
Put $\varphi(x)=\max(0,x-t/2)$, $\mu_0=L$, $\mu_{n+1}=\mathcal M_n(t/2)$ and $\varrho=1+2\beta/t$,
so that $t/2\le\mu_n\le L$ by \eqref{eq:mass} and \eqref{eq:mass-lower}. Say that $i$
\emph{enters} at $r$ if it is valid at $r$ and either $r=0$ or it is not valid at $r-1$, and let
$D_r$ be the sum of $\varphi(\ell_r(i))$ over the $i$ entering at $r$. Then
$\mu_{n+1}\le\varrho\mu_n-D_n$. For $n=0$, $\mu_1\le L-D_0$. In
$\mu_{n+2}-\mu_{n+1}=\sum_i(\varphi(\ell_n(i))-\varphi(\ell_{n+1}(i)))$ a term is at most $\beta$,
and at most $0$ if $\ell_n(i)\le t/2$, when $i$ is valid at $n$; when it is not, $\ell_n(i)=0$ and
the term is $-\varphi(\ell_{n+1}(i))$ or $0$ according as $i$ enters at $n+1$ or not. So
$\mu_{n+2}-\mu_{n+1}\le\beta\card\{i:\ell_n(i)>t/2\}-D_{n+1}\le(2\beta/t)\mu_{n+1}-D_{n+1}$ by
\eqref{eq:mass-lower}. By induction,
$\mu_{n_1}+\sum_{n_0\le r<n_1}D_r\le\varrho^{n_1-n_0}\mu_{n_0}$ for $n_0\le n_1$.

Fix $n<m$, let $C$ be the set of recent $i$ with $\ell_n(i)>Vt$,
$z=t\card C/\mathcal M_n(t)\in[0,1]$ (\eqref{eq:mass-lower}) and $n_0=(n+1)\tm k$. Each $i\in C$
enters at its first valid row $r_i$, and $n_0\le r_i\le n$ as $i$ is recent; so
$\ell_{r_i}(i)\ge Vt-\beta k$ and $\varphi(\ell_{r_i}(i))\ge Vt/4$. As
$\mu_{n+1}\le\mathcal M_n(t)$,
\[
\mu_{n+1}\,zV/4\le\card C\,Vt/4\le\sum_{n_0\le r\le n}D_r,\qquad\text{so}\qquad
\mu_{n+1}(1+zV/4)\le\varrho^k\mu_{n_0} .
\]
With $(1+V/4)^z\le1+zV/4$ and $\log\varrho\le2\beta/t$ this gives
$z\,g(V)\le2k\beta/t+\log\mu_{n_0}-\log\mu_{n+1}$. Summed over $n<m$, the logarithms cancel up
to $\min(m,k)$ terms $\log\mu\le\log L$ and as many terms $-\log\mu\le-\log(t/2)$.

\emph{Step (near times).} Let $A\ge1$, $m\ge2$, $1\le L\le\lambda m$, $V\ge1$, $w\ge0$, $h>0$,
$8Bh\le V$, $2\lambda h\le V\theta$ and $t\ge\max(1,8B\theta)$. Then
\begin{equation}\tag{N}\label{eq:N}
\frac1m\sum_{n<m}Z_n\bigl(V;\mathrm{Near}(w)\bigr)\le
\frac{2Bh+2B\theta/t+2h\lambda/\theta+\log(2L)/m}{g(V)}
+\frac83e_0\Bigl(\frac{2w}{ht}+\frac{\theta}{ht}\Bigr).
\end{equation}
If $L\le Vt$, nothing is counted, as $\ell_n(\xi)\le L$. Otherwise let $k=\fl{ht/\theta}+1$; then
$k\le m$ and $B\theta k\le Vt/4$, and by \cref{lem:geometry} the lengths $\ell_n$ and validity at
$y_n$ satisfy the hypotheses of the previous step with $\beta=B\theta$. Centres recent at $n$
contribute at most $m$ times the first fraction, by that step, $k\le ht/\theta+1$, $t\ge1$ and
$t\log(2L/t)\le2L\le2\lambda m$. The others are valid at $n-k$. Set their terms at the rows
$n\ge m$ to zero and cover the rows $n<(\fl{m/k}+1)k$ by $\fl{m/k}+1\le2m/k$ pieces of exactly $k$
consecutive rows. A centre counted in a piece is valid throughout it with length at least
$Vt-B\theta k\ge3t/4$, so if $Z$ is the set of these centres, $\mathcal M_n(t)\ge3t\card Z/4$ on
the whole piece (\eqref{eq:mass-lower}). Counting centre by centre, the piece contributes at most
$\frac43e_0(2w/\theta+1)$: each of the at most $e_0$ exceptional times (\cref{lem:gaps}(a)) is
within $w$ of at most $2w/\theta+1$ of the times $y_n$, which step by $\theta$. Use $k>ht/\theta$.

\emph{Step (long sections in one row).} Let $b,c$ be multiplicatively independent, $A\ge1$,
$n\in\N$, $t>0$, $1\le V'\le V$, $u_0>0$ and $Bu_0\le V$. Then
\[
Z_n(V)\le5t/\mathcal M_n(t)+2Z_n\bigl(V';\ell_n(\xi)\le Vt\bigr)
+2Z_n\bigl(V;\mathrm{Near}(u_0t)\bigr)+V'/(\sigma u_0).
\]
We may assume $\mathcal M_n(t)>0$. Of the sections with $\ell_n(\xi)>V't$ at most two are not
interior, as two touching one end of $[u,v]$ meet and coincide (\cref{lem:geometry}). Call one
regular if it is interior, longer than $Vt$ and not $\mathrm{Near}(u_0t)$. A regular section with
regular predecessor starts at least $\sigma u_0t$ after it (\cref{lem:gaps}(c), $w=u_0t$); the
other regular ones but the first inject into their nonregular predecessors. As these gaps and
sections are disjoint in $[u,v]$ and
$L-\sum_{\ell_n(\xi)>V't}\ell_n(\xi)\le V'\mathcal M_n(t)$ (\eqref{eq:mass}), at most
$5+2N_1+2N_2+V'\mathcal M_n(t)/(\sigma u_0t)$ sections are longer than $Vt$, $N_1,N_2$ being the
counts in the middle terms.

\emph{Proof of (a).} Let $g=g(1)$ and choose, in this order,
\begin{align*}
&h>0 &&\text{with } 8Bh\le1,\quad 2\lambda h\le\theta,\quad(2B+2\lambda/\theta)h\le\gamma g/4,\\
&\eta_0>0 &&\text{with } \tfrac{16}{3}e_0(C_0+1)\eta_0\le\gamma h/4,\\
&t_2\ge\max(1,8B\theta) &&\text{with } 16B\theta\le\gamma gt_2,\quad
\tfrac{64}{3}e_0\theta\le\gamma ht_2,\\
&m_2\ge2 &&\text{with } 4\log(2\lambda m)\le\gamma gm\text{ for all }m\ge m_2.
\end{align*}
For $\eta\le\eta_0$, $t\ge t_2$ and $m\ge m_2$, \eqref{eq:N} with $V=1$ and
$w=(C_0+1)\eta t$ has right side at most $\gamma$ by these choices.

\emph{Proof of (b).} Put $V_0=1$ and, given $V_k\ge1$, choose in this order
\begin{align*}
&u_k=4V_k/(\sigma\gamma), &&\text{so that } V_k/(\sigma u_k)=\gamma/4,\\
&h_k\ge1 &&\text{with } 512e_0u_k\le3\gamma h_k,\\
&V_{k+1}\ge V_k+1 &&\text{with } Bu_k,\ 8Bh_k,\ 2\lambda h_k/\theta\le V_{k+1}\text{ and }
\tfrac{16}{\gamma}\bigl(2Bh_k+2h_k\lambda/\theta+2\bigr)\le g(V_{k+1}).
\end{align*}
Let $N=\cl{16/\gamma}+1$ and $V_*=V_N$, choose $t_1\ge\max(1,8B\theta)$ with
$256e_0\theta\le3\gamma t_1$, and $m_1\ge2$ with $\log(2\lambda m)\le m$ for $m\ge m_1$. Let
$m\ge m_1$ and $t_1\le t\le L$, so that $2B\theta/t\le1$ and $\log(2L)/m\le1$. For each $k<N$ the
previous step with $(V',V,u_0)=(V_k,V_{k+1},u_k)$, whose last term is $\gamma/4$, and
\eqref{eq:N} with $V=V_{k+1}$, $w=u_kt$ and $h=h_k$, whose right side is at most $\gamma/8$ by these choices, bound $\sum_{n<m}Z_n(V_{k+1})$ by
$5\sum_{n<m}t/\mathcal M_n(t)+\gamma m/2$ plus twice the band sum
$\sum_{n<m}Z_n(V_k;\ell_n(\xi)\le V_{k+1}t)$. The bands $V_kt<\ell_n(\xi)\le V_{k+1}t$, $k<N$,
are disjoint and lie in $t<\ell_n(\xi)$, so by \eqref{eq:mass-lower} the $N$ band sums total at
most $m$ and one is at most $m/N\le\gamma m/16$; finally $Z_n(V_*)\le Z_n(V_{k+1})$ and
$\gamma m/2+\gamma m/8\le\gamma m$.
\end{proof}

\section{Logarithmic summation and moving residues}\label{sec:scales}


This section proves \cref{thm:residues}; by \cref{lem:rows} it suffices to bound the average of
$\log(L/\mathcal M_n(1))$, which telescopes over the scales $t=2^k$. Throughout, $b,c\ge2$,
$s=\card P$, and the notation is that of \cref{lem:geometry,lem:gaps} and of the paragraph before
\cref{prop:averages}.

\begin{lemma}[Group hulls]\label{lem:group-hull}
Let $b,c\ge2$ and $A\ge1$ be integers, let $U\subset\Q$ be finite, and let $u\le v$, $y$, $t>0$,
$K\ge1$, $\eta>0$, $V\ge1$ and $D\ge2V$ be real numbers. Suppose that \eqref{eq:I} holds at $y$
for $t,K,D$ and every set $Z$ of centres allowed in \cref{prop:fixed-time}(b). Write
$\ell(\xi)=\ell_{u,v}(\xi,y)$ and $Q=s+1/\eta$, let $\mathfrak i$ be the set of $\xi\in U$ that are
interior for $(u,v)$ at $y$ with $t<\ell(\xi)\le Vt$ and $\sum_{p\in P}d_p(\xi,y)\ge\eta t$, and let
$\mathfrak B$ be the set of $\xi\in U$ with $\ell(\xi)>0$ that are not interior for $(u,v)$ at $y$
or have $\ell(\xi)>Vt$. Then
\[
t\,\card{\mathfrak i}\le Qt\Bigl(2\card{\mathfrak B}+1
+\frac2{Dt}\Bigl(v-u-\sum_{\xi\in\mathfrak B}\ell(\xi)\Bigr)\Bigr)
+\frac1\eta\Bigl(v-u-\sum_{\xi\in U,\ \ell(\xi)\ge t/K}\ell(\xi)\Bigr).
\]
\end{lemma}

\begin{proof}
For interior $\xi$ write $\lend_\xi=\lend(\xi,y)$ and $\rend_\xi=\rend(\xi,y)$; call
$[\lend_u(\xi,y),\rend_v(\xi,y)]$ the clipped interval of $\xi$ (of length $\ell(\xi)$ when
$\ell(\xi)>0$); by \cref{lem:geometry}(b)(iii) it equals $[\lend_\xi,\rend_\xi]$ for interior $\xi$,
and $\xi$ has a full section at $y$. Put $\Delta=Dt/2\ge Vt$ and call
$\{x:\fl{(x-u)/\Delta}=k\}$ the cell $k\in\Z$. Let $Y$ be the set of interior $\xi\in U$ with
$t/K\le\ell(\xi)\le\Delta$, so $\mathfrak i\subseteq Y$, and for every cell $k$ in the set
$\mathcal K$ of cells containing $\lend_\xi$ for some $\xi\in\mathfrak i$ let $G_k$ consist of
all $\xi\in Y$ with $\lend_\xi$ in cell $k$. The span
$W_k=\max_{G_k}\rend_\xi-\min_{G_k}\lend_\xi$ is less than $2\Delta=Dt$, as the left endpoints
lie in one cell and $\ell\le\Delta$ on $Y$, so \eqref{eq:I} applies to $G_k$. For each $p\in P$ choose a member of $G_k$ at which $d_p(\xi,y)$ is maximal; removing
these at most $s$ members and using $d_p(\xi,y)\ge0$ (\cref{prop:fixed-time}(a)),
\[
\bigl(\card(\mathfrak i\cap G_k)-s\bigr)\eta t
\le\sum_{\xi\in G_k}\sum_pd_p(\xi,y)-\sum_p\max_{\xi\in G_k}d_p(\xi,y)
\le W_k-\sum_{\xi\in G_k}\ell(\xi)+t .
\]
Summing over $\mathcal K$ and dividing by $\eta$,
$t\card{\mathfrak i}\le Qt\card{\mathcal K}+\eta^{-1}\sum_{k\in\mathcal K}(W_k-\sum_{G_k}\ell)$.

The hulls $[\min_{G_k}\lend_\xi,\max_{G_k}\rend_\xi]$ are pairwise disjoint, as left endpoints
in different cells are ordered and positive clipped intervals are disjoint
(\cref{lem:geometry}(b)(ii)). A $\beta\in U$ with $\ell(\beta)\ge t/K$ in no group misses every
hull: otherwise its clipped interval $[\beta^-,\beta^+]$, disjoint from the members of $G_k$, has
$\rend_{\xi_1}<\beta^-$ and $\beta^+<\lend_{\xi_2}$ for some $\xi_1,\xi_2\in G_k$, so either $\beta$
is interior, $\lend_\beta$ lies in cell $k$ and $\ell(\beta)<\Delta$, whence $\beta\in G_k$, or
$\beta^-=u$ or $\beta^+=v$ by \cref{lem:geometry}(b)(iii), which is impossible. As the groups
consist of centres with $\ell\ge t/K$, adding lengths in $[u,v]$ gives
\[
\sum_{k\in\mathcal K}\Bigl(W_k-\sum_{\xi\in G_k}\ell(\xi)\Bigr)
\le v-u-\sum_{\xi\in U,\ \ell(\xi)\ge t/K}\ell(\xi).
\]

For $\xi\in\mathfrak i$ the point $\lend_\xi$ lies in no clipped interval of a member of
$\mathfrak B$. Every cell $k\in\mathcal K$ other than the at most $2\card{\mathfrak B}$ cells
containing an endpoint of such an interval and the cell of $v$ lies in $[u,v]$ and meets none of
these intervals, which would otherwise contain it and some $\lend_\xi$. Adding lengths,
$\card{\mathcal K}\le2\card{\mathfrak B}+1+(v-u-\sum_{\mathfrak B}\ell)/\Delta$, and the lemma
follows from the three bounds.
\end{proof}

\begin{proposition}[Logarithmic loss]\label{prop:log-loss}
Assume \hypS. Let $b,c\ge2$ be multiplicatively independent integers, let $0<\lambda_-\le\lambda_+$
and $\alpha>0$ be real numbers, and let $(\delta_m)_{m\in\N}$ be a sequence of real numbers with
$\delta_m\to0$. Then there are $C'\in\R$ and $m_0\in\N$ such that for every $m\ge m_0$ and all
$A,J,L\in\N$ and $H\in\Z$ with $A\ge1$, $\lambda_-m\le L\le\lambda_+m$ and $(A,J,H,L)$
$\delta_m$-regular at $m$,
\[
\sum_{n<m}\log\frac{L}{\mathcal M_n(1)}\le m\bigl(\alpha\log m+C'\bigr).
\]
\end{proposition}

\begin{proof}
\emph{Step (one scale).} Fix $A\ge1$, $J,m,L,n\in\N$, $H\in\Z$ and real numbers $t>0$, $K\ge1$,
$\eta>0$, $V\ge1$ and $D\ge2V$ with $2V/D\le\eta^2$. Suppose that \eqref{eq:I} holds at $y_n$ as
in \cref{lem:group-hull} and that $\mathcal M_n(t/K)\le\eta^2\mathcal M_n(t)$ (the mass test). Put
$Q=s+1/\eta$, $X=t/\mathcal M_n(t)$ and $w=(C_0+1)\eta t$. We show
\begin{equation}\tag{$\ast$}
Z_n(1)\le2X+(1+2Q)Z_n(V)+Z_n(1;\mathrm{Near}(w))+Q(5X+\eta^2)+\eta .
\end{equation}
If $\mathcal M_n(t)=0$, the left side is $0$ and the right side at least $\eta$; so let $M=\mathcal M_n(t)>0$, and let $\mathfrak i$ and $\mathfrak B$ be the sets of
\cref{lem:group-hull} for $U$, $u$, $v$ and $y=y_n$, so that $\ell=\ell_n$ and $v-u=L$. Every
$\xi\in U$ with $\ell_n(\xi)>t$ lies in one of four sets: the centres with positive clipped length
that are not interior, at most two, since each clipped interval contains $u$ or $v$ by
\cref{lem:geometry}(b)(iii) and these intervals are disjoint; the set $\mathfrak g$ of $\xi$ with
$\ell_n(\xi)>Vt$; the set of $\xi$ with $\ell_n(\xi)>t$ and $\mathrm{Near}(w)$; and $\mathfrak i$.
Indeed an interior $\xi$ with $\sum_pd_p(\xi,y_n)<\eta t$ has, by \cref{lem:gaps}, an exceptional
time within $C_0\eta t<w$ of $y_n$. Hence
$Z_n(1)\le2X+Z_n(V)+Z_n(1;\mathrm{Near}(w))+t\card{\mathfrak i}/M$. In \cref{lem:group-hull},
$\card{\mathfrak B}\le2+\card{\mathfrak g}$; $L-\sum_{\mathfrak B}\ell_n\le VM$, because
$\ell_n(\xi)\le V\min(\ell_n(\xi),t)$ for $\xi\notin\mathfrak B$ and $0\le L-\sum_U\ell_n$; and
$L-\sum_{\ell_n\ge t/K}\ell_n\le\mathcal M_n(t/K)$ by \eqref{eq:mass}. So
$t\card{\mathfrak i}\le Qt(5+2\card{\mathfrak g}+2VM/(Dt))+\mathcal M_n(t/K)/\eta$, and dividing by
$M$, with $2V/D\le\eta^2$ and the mass test, $t\card{\mathfrak i}/M\le Q(5X+2Z_n(V)+\eta^2)+\eta$,
which gives $(\ast)$.

\emph{Step (parameters).} The following choices do not depend on $A,J,H,L$; $t_0$ is taken for
the $D$ and $K$ of the display, which depend only on $\eta$, $V_*$ and $\gamma$. Put
$\gamma=\alpha\log2/4$, let $\eta_0$ be given by \cref{prop:averages}(a) for $\lambda_+$ and
$\gamma$, put $\eta=\min(\eta_0,1,\gamma/(27+18s))$ and let $t_2\ge1$ and $m_2$ be given there for
this $\eta$. Let $V_*\ge1$, $t_1\ge1$ and $m_1$ be given by \cref{prop:averages}(b) for $\lambda_+$
and the tolerance $\eta^2$, let $t_0>0$ be given by \cref{prop:fixed-time}(b) for $D$ and $K$
below, and let $m_4$ be such that $\delta_m<\eta^2\lambda_-/2$ for $m\ge m_4$. Put
\[
\begin{aligned}
D&=2V_*/\eta^2, &\qquad \Gamma&=-2\log\eta,\\
k'&=\cl{(\log2+\Gamma)/\gamma}+1, & K&=2^{k'},\\
k_0&=\cl{\max(t_0,t_1,t_2)}, & k_1&=\cl{1/\eta^2},\\
m_0&=\max\bigl(m_1,m_2,m_4,\cl{4/(\eta^2\lambda_-)}+1\bigr), &
C'&=(k_0+k_1)\log2+(\log2+\Gamma)+\tfrac34\alpha(\log\lambda_++\log2).
\end{aligned}
\]
Then $D\ge2V_*$, $2V_*/D=\eta^2$, $\Gamma\ge0$, $\log2+\Gamma\le k'\gamma$ and $\eta^22^{k_1}\ge1$.

\emph{Step (good scales).} Fix $m\ge m_0$ and a window as in the statement. Then $m\ge1$ and
$L\ge\lambda_-m>0$, so $L\ge1$. Put $\tau=(\max(\delta_mm,0)+2)/L$. Since
$\max(\delta_mm,0)\le\eta^2\lambda_-m/2$ and $2\le\eta^2\lambda_-m/2$, we have $\tau\le\eta^2$, and
by \cref{lem:rows} regularity gives $\ell_n(\xi)\le\tau L$ for all $\xi$ and $n<m$. Let
$k_{\mathrm{top}}=\fl{\log_2L}+1$ and let $\chi_n(k)$ be $Z_n(1)$ at $t=2^k$ if
$\mathcal M_n(2^k/K)\le\eta^2\mathcal M_n(2^k)$ and $0$ otherwise. We claim that for
$k_0\le k<k_{\mathrm{top}}\tm k_1$
\begin{equation}\tag{$\dagger$}
\sum_{n<m}\chi_n(k)\le m\Psi,\qquad \Psi=(2+5Q)\eta^2+6(1+2Q)\eta^2+\gamma+Q\eta^2+\eta\le2\gamma .
\end{equation}
Let $t=2^k$. Then $t>k\ge\max(t_0,t_1,t_2)$ and $2^{k_1}t\le L$, so $t\le\eta^2L\le L$, and
\eqref{eq:mass-ratio} gives $X_n=t/\mathcal M_n(t)\le\max(t/L,\tau)\le\eta^2$.
\Cref{prop:fixed-time} gives \eqref{eq:I} at every time for $t,K,D$, so on every row passing the
mass test $(\ast)$ holds with $V=V_*$; on the other rows $\chi_n(k)=0$ is at most its right side,
which is nonnegative. Summing over $n<m$, with $\sum_nX_n\le m\eta^2$,
$\sum_nZ_n(V_*)\le\eta^2m+5\sum_nX_n\le6\eta^2m$ by \cref{prop:averages}(b) (as $t_1\le t\le L$,
$1\le L\le\lambda_+m$ and $m\ge m_1$) and
$\sum_nZ_n(1;\mathrm{Near}(w))\le\gamma m$ by \cref{prop:averages}(a), gives the first
inequality. For the second, $Q\eta^2=s\eta^2+\eta$, so
$\Psi=8\eta^2+18s\eta^2+19\eta+\gamma\le(27+18s)\eta+\gamma\le2\gamma$, using $\eta^2\le\eta$.

\emph{Step (one row over all scales).} Fix $n<m$ and put $f(k)=\log\mathcal M_n(2^k)$; by
\eqref{eq:mass-lower} $\mathcal M_n(t)\ge\min(t,L)>0$ for $t>0$. Since every
$\ell_n(\xi)\le L\le2^{k_{\mathrm{top}}}$, \eqref{eq:mass} gives $\mathcal M_n(2^{k_{\mathrm{top}}})=L$,
so $\log(L/\mathcal M_n(1))=\sum_{k<k_{\mathrm{top}}}(f(k+1)-f(k))$, and by \eqref{eq:mass-log}
every increment lies in $[0,\log2]$ and is at most $Z_n(1)$ at $t=2^k$. The at most $k_0+k_1$
indices outside the middle range $k_0\le k<k_{\mathrm{top}}\tm k_1$ cost at most $(k_0+k_1)\log2$. In the middle range a scale passing the mass test
costs at most $\chi_n(k)$. Call $k$ failing if $\mathcal M_n(2^k/K)>\eta^2\mathcal M_n(2^k)$. If $k$
fails and $a\le k<a+k'$, then $2^k/K\le2^a$, so
$\mathcal M_n(2^a)\ge\mathcal M_n(2^k/K)>\eta^2\mathcal M_n(2^k)$ and $f(k)-f(a)\le\Gamma$. In a
block $a\le k<a+k'$ containing a failing scale let $k^*$ be the last one; as the increments are
nonnegative, the failing increments of the block together cost at most
$f(k^*+1)-f(a)=(f(k^*+1)-f(k^*))+(f(k^*)-f(a))\le\log2+\Gamma$. The middle range is covered by
$N+1$ consecutive blocks starting at $k_0$, where $N=\fl{N'/k'}$ and
$N'=k_{\mathrm{top}}\tm k_1\tm k_0$ is the number of middle scales. Hence
\[
\log\frac{L}{\mathcal M_n(1)}\le(k_0+k_1)\log2+\sum_{k_0\le k<k_{\mathrm{top}}\tm k_1}\chi_n(k)
+(N+1)(\log2+\Gamma).
\]

\emph{Step (sum over the rows).} Summing over $n<m$ and applying $(\dagger)$ to each middle scale,
\[
\sum_{n<m}\log\frac{L}{\mathcal M_n(1)}\le m\bigl((k_0+k_1)\log2+N'\Psi+(N+1)(\log2+\Gamma)\bigr).
\]
Here $N'\le k_{\mathrm{top}}$ and $Nk'\le k_{\mathrm{top}}$, so $N'\Psi\le2\gamma k_{\mathrm{top}}$
and $N(\log2+\Gamma)\le Nk'\gamma\le\gamma k_{\mathrm{top}}$. As $2^{\fl{\log_2L}}\le L\le\lambda_+m$
and $\log m\ge0$, $3\gamma k_{\mathrm{top}}=\frac34\alpha k_{\mathrm{top}}\log2
\le\frac34\alpha(\log\lambda_++\log2)+\alpha\log m$, and the bracket is at most
$\alpha\log m+C'$.
\end{proof}

\begin{proof}[Proof of \cref{thm:residues}]
Put $\varepsilon_1=\min(\varepsilon,1)$, take $C'$ and $m_3$ from \cref{prop:log-loss} for
$\alpha=\eta\varepsilon_1/4$, and let $m\ge m_3$ be so large that $\log m>0$,
$C'\le\alpha\log m$ and $\varepsilon_1\log m\ge2(\log4-\log\lambda_-)$. Then $L\ge\lambda_-m$
gives $L\ge1$ and $0<\min(1,L)\le\mathcal M_n(1)\le L$ by \eqref{eq:mass} and
\eqref{eq:mass-lower}, so every loss $\log(L/\mathcal M_n(1))$ is nonnegative. A row $j=J+n$ with
$F_j<m^{1-\varepsilon}$ has $\mathcal M_n(1)\le3F_j+1\le4m^{1-\varepsilon_1}$ by \cref{lem:rows},
hence loss at least $\varepsilon_1\log m+\log\lambda_--\log4\ge\frac12\varepsilon_1\log m>0$. So
the number of such rows times $\frac12\varepsilon_1\log m$ is at most
$m(\alpha\log m+C')\le\eta m\cdot\frac12\varepsilon_1\log m$.

For the residue counts, let $\alpha>0$ be arbitrary, let $C'$ and $m_0$
be given by \cref{prop:log-loss} for this $\alpha$, and put $C=C'+\log3$. For $m\ge\max(m_0,1)$ and
every $(A,J,H,L)$ as in \cref{prop:log-loss}, $L\ge\lambda_-m>0$ gives $L\ge1$, so
$0<\min(1,L)\le\mathcal M_n(1)\le3F_{J+n}+1\le3(1+F_{J+n})$ for $n<m$ by \eqref{eq:mass-lower} and
\cref{lem:rows}. Hence $\log(L/(1+F_{J+n}))\le\log(L/\mathcal M_n(1))+\log3$, and summing over
$n<m$ and applying \cref{prop:log-loss},
\begin{equation}\tag{LC}\label{eq:log-counts}
\sum_{J\le j<J+m}\log\frac{L}{1+F_j(b,c,A,H,L)}\le m\bigl(\alpha\log m+C\bigr).
\end{equation}
The added $1$ keeps the quotient positive when $F_j=0$.
\end{proof}

For integers $b,c\ge2$, a real $\lambda_->0$ and real numbers $\delta_m\to0$ there is $m_0\in\N$
such that for every $m\ge m_0$ and all $A,J,L\in\N$ and $H\in\Z$ with $A\ge1$, $\lambda_-m\le L$
and $(A,J,H,L)$ $\delta_m$-regular at $m$, every $j$ with $J\le j<J+m$ has $F_j(b,c,A,H,L)\ge1$.

\section{Application to powers}\label{sec:windows}


\subsection{Subgroup tests for power arrays}\label{sec:windows-tests}

\begin{proposition}[Subgroup tests for powers]\label{prop:power-tests}
Assume \hypS. Let $b,c\ge2$ be multiplicatively independent, let $p$ be a prime with $p\mid b$ and
$p\nmid c$, let $u\ge1$ and $\Lambda$ be natural numbers, let $0<\lambda_-\le\lambda_+$ be real,
and let $J,H,L\colon\N\to\N$ satisfy $m\le J_m$, $J_m+m\le\Lambda m$ and $L_m\le\lambda_+m$ for
every $m$, and $\lambda_-m\le L_m$ and $H_m+L_m\le\len{\Dg{uc^{J_m}}}$ for all sufficiently large
$m$. Let $(R,L,x)$ be the circle array with $R_m=m$, the given $L_m$, and
$x_m(r,i)=x_u(J_m+r,H_m+i)$. Then for every integer $q\ge1$ there is a real $\eta_q>0$ such that
for every real $e>0$
\[
\Bad_m\bigl(\{z\in\T:\eta_q\le\nint{qz}\},e\bigr)\to0\qquad(m\to\infty).
\]
\end{proposition}

\begin{proof}
\emph{Step (separation).} Let $A\ge1$ be a natural number. For every real $\gamma>0$ there is
$j_0$ such that for all $j\ge j_0$ and all $h_1,h_2\in\N$ with $h_1<h_2$, $h_2\le\len{\Dg{Ac^j}}$
and $v_p(A)<h_2$: if some $Z\in\Z$ satisfies $b^{h_2}\mid Z$ and $\abs{Ac^j-Z}\le b^{h_1}/2$, then
$h_2-h_1<\gamma j$.

Let $S$ be the set of prime divisors of $bc$ and $\varepsilon=\gamma\log b/(2\log c)>0$. Apply
\hypS{} with $k=2$, $L_\infty=\bigl(\begin{smallmatrix}1&0\\1&-1\end{smallmatrix}\bigr)$ (so
$(L_\infty z)=(z_0,z_0-z_1)$, $\det L_\infty=-1$) and $L_s$ the identity for every $s\in S$; this gives
a finite set $\mathcal W$ of proper subspaces of $\Q^2$. If $v,v'$ lie in one $U\in\mathcal W$ and
$v_0,v'_0\ne0$, then $v_1/v_0=v'_1/v'_0$, since otherwise $v_0v'_1-v_1v'_0\ne0$ and $v,v'$ span
$\Q^2$. Let $r_U$ be this common ratio ($r_U=0$ if $U$ has no vector with $v_0\ne0$), and let
$\vartheta>0$ satisfy $\vartheta\le\abs{r_U-1}$ for every $U\in\mathcal W$ with $r_U\ne1$. Choose $j_0$ such that
for $j\ge j_0$
\[
\log A+\varepsilon\log(2A)\le\tfrac12\gamma j\log b\qquad\text{and}\qquad
b\exp(-\gamma j\log b)<\vartheta .
\]
Let $j\ge j_0$ and $h_1,h_2,Z$ be as above, put $y=Ac^j\ge1$, and suppose $h_2-h_1\ge\gamma j$.
First, $Z\ne y$: otherwise $p^{h_2}\mid b^{h_2}\mid Ac^j$, hence $p^{h_2}\mid A$ because
$p\nmid c$, against $v_p(A)<h_2$. Next, $b^{h_2}\le b^{\len{\Dg y}}\le by$, hence
$b^{h_1+1}\le b^{h_2}\le by$ and $b^{h_1}\le y$; so $\abs{y-Z}\le y$, $\abs Z\le2y$, and
$N=\max(\abs y,\abs Z)$ satisfies $1\le N\le2y$. Also
$b^{h_1}/b^{h_2}=b^{-(h_2-h_1)}\le\exp(-\gamma j\log b)$.

By the product formula, $\prod_{s\in S}\absp ns=n^{-1}$ for every positive integer $n$ whose
prime factors lie in $S$. Since $\absp As\le1$ and
$\absp{Z'}s\le1$ for integers, $\prod_{s\in S}\absp ys\le c^{-j}$ and, writing $Z=b^{h_2}Z'$,
$\prod_{s\in S}\absp Zs\le b^{-h_2}$. The quantity of \hypS{} at $z=(y,Z)$ is therefore
\[
\abs y\,\abs{y-Z}\prod_{s\in S}\absp ys\absp Zs
\le yc^{-j}\cdot\frac{b^{h_1}}2\cdot b^{-h_2}\le A\exp(-\gamma j\log b)
=\exp(\log A-\gamma j\log b).
\]
As $\log N\le\log2+\log A+j\log c$ and $\varepsilon j\log c=\frac12\gamma j\log b$, the choice of
$j_0$ gives $\log A-\gamma j\log b\le-\varepsilon\log N$, so the quantity is at most
$N^{-\varepsilon}$. Hence $(y,Z)\in U$ for some $U\in\mathcal W$; as $y\ne0$, $r_U=Z/y\ne1$, and
$\vartheta\le\abs{Z/y-1}$. But
$\abs{Z/y-1}=\abs{y-Z}/y\le b^{h_1}/y\le(b^{h_1}/b^{h_2})(by)/y\le b\exp(-\gamma j\log b)<\vartheta$, a
contradiction.

\emph{Step (regularity).} For every $\Lambda\in\N$ there are a real sequence $\delta_m\to0$ and
$m_0$ such that for all $m\ge m_0$, $J,L\in\N$ and $H\in\Z$ with $m\le J$, $J+m\le\Lambda m$,
$v_p(A)+2\le H$ and $H+L\le\len{\Dg{Ac^J}}$, the quadruple $(A,J,H,L)$ is $\delta_m$-regular at
$m$. Indeed, with $N_i$ a threshold $j_0$ of the previous step for $\gamma=1/(i+1)$, let $I_m$ be the
largest $i\le m$ with $N_0,\dots,N_i\le m$ (or $0$) and $\delta_m=\Lambda/(I_m+1)\to0$; for
$m\ge N_0$ the previous step holds with $\gamma=1/(I_m+1)$ at every $j\ge m$. In a test of regularity at a row $j$, $h_1\ge H-1\ge v_p(A)+1$, so both heights are
natural, $v_p(A)<h_2$ and $h_2\le H+L\le\len{\Dg{Ac^J}}\le\len{\Dg{Ac^j}}$; integrality at $h_2$ gives
$Z=gb^{h_2}=\xi c^j$ with $g\in\Z$, and the error test at $h_1$ gives
$\abs{Ac^j-Z}=\abs{A-\xi}c^j\le b^{h_1}/\kappa\le b^{h_1}/2$. As $m\le j\le\Lambda m$, the
previous step yields $h_2-h_1<j/(I_m+1)\le\delta_mm$.

\emph{Conclusion.} Fix $q\ge1$, put $A=qu$, $\nu=v_p(A)$ and $\eta_q=\rho$, let $e>0$,
$e_1=\min(e,1/2)$ and $\eta>0$, and let $(\delta_m)$ be given by the step on regularity for $A$ and
$\Lambda$. For all large $m$: $\lambda_-m\le L_m$, $H_m+L_m\le\len{\Dg{uc^{J_m}}}$,
$2(\nu+2)\le\lambda_-m$, $(\lambda_+m)^{1-e_1}\le m^{1-e_1/2}$, the step on regularity applies,
and \cref{thm:residues} with $\lambda_-/2$, $e_1/2$ and $\eta/2$ in place of $\lambda_-$,
$\varepsilon$ and $\eta$ holds at $m$. Put $H'=\max(H_m,\nu+2)$ and $L'=H_m+L_m-H'$. Then
$\lambda_-m/2\le L_m-(\nu+2)\le L'\le\lambda_+m$ and
$H'+L'\le\len{\Dg{uc^{J_m}}}\le\len{\Dg{Ac^{J_m}}}$, so $(A,J_m,H',L')$ is $\delta_m$-regular at
$m$, and at most $\eta m/2$ rows $j\in[J_m,J_m+m)$ have $F_j(b,c,A,H',L')<m^{1-e_1/2}$. If a row
$r<m$ has fewer than $L_m^{1-e}$ hits in $\{z:\rho\le\nint{qz}\}$ and $j=J_m+r$, then by
\eqref{eq:power-array} $h\mapsto h-H_m$ maps the heights counted by $F_j(b,c,A,H',L')$
injectively to these hits, and as $L_m\ge1$,
\[
F_j(b,c,A,H',L')<L_m^{1-e}\le L_m^{1-e_1}\le(\lambda_+m)^{1-e_1}\le m^{1-e_1/2}.
\]
Hence $0\le\Bad_m(\{z:\rho\le\nint{qz}\},e)\le\eta/2$ for all large $m$, and $\eta>0$ is
arbitrary.
\end{proof}

\subsection{Every long factor of the full expansion}\label{sec:windows-factors}

\begin{proposition}[Full digits with a missing prime]\label{prop:missing-prime}
Assume \hypS. Let $b,c\ge2$ be multiplicatively independent, let $p$ be a prime with $p\mid b$ and
$p\nmid c$, let $u\ge1$, let $w$ be a nonempty word with all letters less than $b$, and let
$\delta,\varepsilon>0$ be real. Let $X$ be the set of $j\in\N$ for which some factor $V$ of
$\Dg{uc^j}$ satisfies $\delta j\le\len V$ and $\occ(w,V)<j^{1-\varepsilon}$. Then $X$ has natural
density zero, that is, $\card(X\cap[1,M])/M\to0$ as $M\to\infty$.
\end{proposition}

\begin{proof}
Apart from $j=0$, $X$ can only grow when $\delta$ or $\varepsilon$ decreases, so we may assume
$\delta\le1/b$ and $\varepsilon\le1/2$. Let $\ell=\len w\ge1$, let $k_w=\sum_{i<\ell}w_ib^{\ell-1-i}<b^\ell$ be the
value of $w$ in base $b$, $I_w=\pi\bigl((k_w/b^\ell,(k_w+1)/b^\ell)\bigr)$, $d(j)=\len{\Dg{uc^j}}$,
$D_c=\len{\Dg c}$, $D_u=\len{\Dg u}$ and
\[
P_0=\cl{4(D_c+1)/\delta}+1,\qquad K_0=\cl{16D_c/\delta}+2,
\]
so that $P_0\ge1$ and $\delta P_0\ge4(D_c+1)$.

\emph{Step (reading digits).} Let $N\in\N$ and $\ell\le h\le\len{\Dg N}$. If
$\pi(N/b^h)\in I_w$, then the $\ell$ letters of $\Dg N$ beginning at index $\len{\Dg N}-h$ form
$w$. Indeed, the fractional part of $N/b^h$ lies in $(k_w/b^\ell,(k_w+1)/b^\ell)$, so
$\fl{N/b^{h-\ell}}\bmod b^\ell=k_w$, the value of the $\ell$ digits of $N$ at the positions
$h-\ell,\dots,h-1$; digit lists of equal length with equal value coincide, so these digits, read
from the most significant one, form $w$. If $V$ is the factor of $\Dg N$ of length $L'$ from index $s$, then
$i\mapsto i-s$ maps the indices $i$ with $s\le i$, $i+\ell\le s+L'$ at which $w$ begins injectively
to starts counted by $\occ(w,V)$.

\emph{Step (moving segments).} For $\beta<P_0$, $k<K_0$ and $m\in\N$ let
$D_m=\fl{\delta P_0m/4}$, $d^*_m=d((P_0+\beta)m)$, $H_m=kD_m+\ell$ if $(k+1)D_m\le d^*_m$ and
$H_m=\ell$ otherwise, $L_m=D_m\tm\ell$, and let $B_m^{\beta,k}$ be the set of rows $r<m$ with
fewer than $L_m^{1-\varepsilon/2}$ hits in $I_w$ of the circle array with $R_m=m$, these $L_m$ and
$x_m(r,i)=x_u((P_0+\beta)m+r,H_m+i)$. Then $\card B_m^{\beta,k}/m\to0$. Indeed, eventually
$D_m\ge\delta P_0m/8+\ell$, hence $\delta P_0m/16\le L_m\le\delta P_0m/4$. With $J=(P_0+\beta)m$,
$2^J\le uc^J<b^{d^*_m}\le2^{bd^*_m}$ gives $J<bd^*_m$, so $D_m\le P_0m/(4b)\le J/(4b)<d^*_m$ by
$\delta\le1/b$, and $H_m+L_m\le d^*_m$, as $H_m+L_m$ is $(k+1)D_m$ or $D_m$. \Cref{prop:power-tests}
with $J_m=(P_0+\beta)m$, $\Lambda=P_0+\beta+1$, $\lambda_-=\delta P_0/16$ and
$\lambda_+=\delta P_0/4$ gives the hypothesis of \cref{thm:transfer}; its two relations hold by
\eqref{eq:power-array}, and \cref{thm:transfer} for the arc $I_w$ and $e=\varepsilon/2$ gives the
claim.

\emph{Covering.} Let $m$ be so large that $m>0$, $D_m\ge\delta P_0m/8+\ell+1$,
$8(D_u+2)\le\delta P_0m$ and $(2P_0m)^{1-\varepsilon}\le(\delta P_0m/16)^{1-\varepsilon/2}$ (the
last since $m^{\varepsilon/2}\to\infty$), and let $j\in X$ with $P_0m\le j<2P_0m$. Write $j=J+r$
with $J=(P_0+\beta)m$, $\beta=\fl{j/m}-P_0<P_0$ and $r<m$, and put $D=D_m$. Since
$x<b^{\len{\Dg x}}$, lengths satisfy $\len{\Dg{xy}}\le\len{\Dg x}+\len{\Dg y}$ and
$\len{\Dg{c^r}}\le rD_c+1$; with monotonicity,
\[
d(J)\le d(j)\le d(J)+mD_c+1,\qquad d(J)\le D_u+JD_c+1 .
\]
Let $V$ be the factor of $\Dg{uc^j}$ from index $s$ with $\delta j\le\len V$ and
$\occ(w,V)<j^{1-\varepsilon}$. Then $\len V\ge\delta P_0m\ge2D+d(j)-d(J)$, because
$2D\le\delta P_0m/2$ and $mD_c+1\le\delta P_0m/2$. Let $g=d(j)-s-\len V$ be the number of letters
after $V$ and $k=\fl{(g+D-1)/D}$, so that $g\le kD$ and $(k+1)D\le g+2D\le d(J)-s\le d(J)$. Then
$H_m=kD+\ell$, and $k<K_0$, since $D\ge\delta P_0m/8$, $D_u+1\le\delta P_0m/8$ and $J\le2P_0m$ give
$(k+1)\delta P_0m/8\le D_u+2P_0mD_c+1\le(1+16D_c/\delta)\,\delta P_0m/8$. For $i<L_m=D-\ell$ the
height $h=kD+\ell+i$ satisfies $\ell\le h<(k+1)D\le d(j)-s$ and $h-\ell\ge g$, so the word of
length $\ell$ at index $d(j)-h$ lies in $V$. By the step on reading digits the hits of $I_w$ in row
$r$ give distinct occurrences of $w$ in $V$, and their number is at most
\[
\occ(w,V)<j^{1-\varepsilon}\le(2P_0m)^{1-\varepsilon}\le(\delta P_0m/16)^{1-\varepsilon/2}
\le L_m^{1-\varepsilon/2}.
\]
So $r\in B_m^{\beta,k}$, and $\card(X\cap[P_0m,2P_0m))/m\le\sum_{\beta,k}\card B_m^{\beta,k}/m\to0$.

\emph{Density.} Let $\eta>0$ and $m_0$ be such that
$\card(X\cap[P_0m,2P_0m))<\eta m/4$ for $m\ge m_0$. Applying this at $m=2^i$ for $i\ge m_0$ and
summing the blocks, $\card(X\cap[P_02^{m_0},P_02^{m_0+n}))\le\frac\eta4 2^{m_0+n}$ for every $n$.
For $M\ge P_0$ let $N'=\max(\fl{\log_2(M/P_0)}+1,m_0)$, so that $M<P_02^{N'}$ and
$2^{N'}\le2M+2^{m_0}$. Hence $\card(X\cap[1,M])\le P_02^{m_0}+\frac\eta4(2M+2^{m_0})<\eta M$ for
$M$ large.
\end{proof}

\subsection{Terminal zeros and the proof of the main theorem}\label{sec:finish}

\begin{lemma}[Diagonal selection]\label{lem:diagonal}
Let $(X_k)_{k\in\N}$ be sets of natural numbers, each of natural density zero. There is a set
$E\subseteq\N$ of natural density one such that for every $k$ there is $n_k$ with $n\notin X_k$ for
every $n\in E$ with $n\ge n_k$.
\end{lemma}

\begin{proof}
For each $k$ choose $N_k$ with $\card(X_k\cap[1,m])<2^{-k}m$ for $m\ge N_k$, let $Y$ be the set of
$n$ with $n\in X_k$ for some $k$ such that $\max(k,N_k)\le n$, and $E=\N\setminus Y$; no $n\in E$
with $n\ge\max(k,N_k)$ lies in $X_k$. Given $\eta>0$, choose $K$ with $2^{-K}<\eta/4$ and let
$m\ge1$ be so large that $\sum_{k<K}\card(X_k\cap[1,m])<\eta m/2$. A witness $k\ge K$ of
$n\in Y\cap[1,m]$ satisfies $k\le m$ and $N_k\le m$, so $\card(X_k\cap[1,m])<2^{-k}m$, and
$\card(Y\cap[1,m])<\eta m/2+m\sum_{k=K}^m2^{-k}<\eta m/2+2^{1-K}m<\eta m$. So $Y$ has natural
density zero, and $E$ has natural density one as $\card(E\cap[1,m])=m-\card(Y\cap[1,m])$.
\end{proof}

\begin{proof}[Proof of \cref{thm:words}]
Let $a,b\ge2$ and $t\ge1$. Write $V0^s$ for the word $V$ followed by $s$ zeros. For $N\in\N$,
$\Dg N=\Ds N\,0^z$ with $z$ the number of terminal zeros, and $N=b^zQ$ with $Q<b^{\len{\Ds N}}$
the number whose digit list is $\Ds N$. The digits of $b^sm$ are those of $m$ followed by $s$ zeros, whence the \emph{shift identity}
\[
\Ds{b^sm}=\Ds m,\qquad \Dg{b^sm}=\Dg m\,0^s\qquad(s\in\N,\ m\ge1).
\]

\emph{Step (extraction).} If $a,b$ are multiplicatively independent, there are a prime $p\mid b$
and $f,e,k\in\N$ with $f\ge1$, $k\ge2$, $a^f=b^ek$, $p\nmid k$, and $b,k$ multiplicatively
independent. Choose a prime $p\mid b$ minimising $v_p(a)/v_p(b)$ and put $e=v_p(a)$, $f=v_p(b)$.
Minimality gives $e\,v_q(b)\le f\,v_q(a)$ for every prime $q\mid b$, so $b^e\mid a^f$; write
$a^f=b^ek$. Then $k\ge2$, as $a^f\ne0$ and $a^f\ne b^e$ by independence.
Comparing $v_p$ gives $fe=ef+v_p(k)$, so $p\nmid k$. If $b^x=k^y$, then $a^{fy}=b^{ey+x}$, so
$fy=0$ by independence, whence $y=0$, $b^x=1$ and $x=0$.

\emph{Step (linear stripped length).} If $a,b$ are multiplicatively independent, there is
$\delta_1>0$ with $\len{\Ds{ta^n}}\ge\delta_1n$ for all large $n$. With $p,e,f,k$ as above put
$v=v_p(t)$, write $N=ta^n=b^zQ$ and $\ell=\len{\Ds N}$, so $Q<b^\ell$. As $p^{fz}\mid N$ and
$v_p(N)=v+ne$, $fz\le v+ne$. Since $N^f=t^fk^nb^{en}$ and $N^f=b^{fz}Q^f\le b^{v+en}Q^f$, cancelling
$b^{en}$ and using $t\ge1$, $k\ge2$ and $b<2^b$,
\[
2^n\le k^n\le b^vQ^f<b^{v+\ell f}\le2^{b(v+\ell f)},
\]
so $n<bv+b\ell f$, and $n\ge2bv$ gives $n\le2bf\ell$. Take $\delta_1=1/(2bf)$.

\emph{Step (each exceptional set).} Assume \hypS{} and that $a,b$ are multiplicatively independent.
For every nonempty word $w$ with letters less than $b$ and all real $\delta,\varepsilon>0$, the set
of $(w,\delta,\varepsilon)$-exceptional $n$ has natural density zero. Take $p,e,f,k$ as above and
$\varepsilon_1=\min(\varepsilon,1/2)$. For $l<f$, \cref{prop:missing-prime} with $c=k$, $u=ta^l$
makes the set $Z_l$ of $i$ such that some factor $V$ of $\Dg{ta^lk^i}$ has $\len V\ge\delta i$ and
$\occ(w,V)<i^{1-\varepsilon_1/2}$ of density zero. Fix $i_0$ with
$(2fi)^{1-\varepsilon_1}\le i^{1-\varepsilon_1/2}$ for $i\ge i_0$. Let $n\ge f(i_0+1)$ be
exceptional with factor $V$, and $n=fi+l$, $l<f$, so $i_0<i\le n\le2fi$. As
$ta^n=b^{ei}\,ta^lk^i$, $V$ is a factor of $\Ds{ta^lk^i}$, which is a prefix of $\Dg{ta^lk^i}$,
with $\len V\ge\delta n\ge\delta i$ and $\occ(w,V)<n^{1-\varepsilon}\le(2fi)^{1-\varepsilon_1}\le
i^{1-\varepsilon_1/2}$; so $i\in Z_l$. Thus $[1,M]$ contains at most
$f(i_0+1)+\sum_{l<f}\card(Z_l\cap[1,M])$ exceptional $n$; divide by $M$.

\emph{Step (one set).} Assume \hypS{} and independence. Let $r\mapsto(w_r,i_r,j_r)$ be a bijection
from $\N$ onto the triples of a word and two natural numbers, and let $X_r$ be the set of
$(w_r,1/(i_r+1),1/(j_r+1))$-exceptional $n$ if $w_r$ is nonempty with letters less than $b$, and
$X_r=\emptyset$ otherwise; by the previous step \cref{lem:diagonal} gives a set $E$. Given $w$,
$\delta$, $\varepsilon$ as in (a), choose $i,j$ with $1/(i+1)<\delta$ and $1/(j+1)<\varepsilon$,
and let $r$ index $(w,i,j)$. For $n\ge1$ a $(w,\delta,\varepsilon)$-exceptional $n$ is
$(w,1/(i+1),1/(j+1))$-exceptional, as $n/(i+1)\le\delta n$ and $n^{1-\varepsilon}\le
n^{1-1/(j+1)}$; so every large $n\in E$, lying outside $X_r$, is not
$(w,\delta,\varepsilon)$-exceptional. Taking $\delta=\delta_1$ of the length step and the factor
$\Ds{ta^n}$ of itself, $\occ(w,\Ds{ta^n})\ge n^{1-\varepsilon}$ for large $n\in E$, and the same
bound holds in $\Dg{ta^n}$, of which $\Ds{ta^n}$ is a prefix. This is part (a).

\emph{Step (periodicity).} If $a,b$ are not multiplicatively independent, there are $x,y\ge1$ with
$a^x=b^y$ such that $\Ds{ta^{n+x}}=\Ds{ta^n}$ and $\Dg{ta^{n+x}}=\Dg{ta^n}\,0^y$ for every
$n\in\N$. Indeed $a^x=b^y$ with $(x,y)\ne(0,0)$, and then $x,y\ge1$ as $a,b\ge2$. So $ta^{n+x}=b^y\,ta^n$ with $ta^n\ge1$, and the shift identity gives both
equalities.

\emph{Step (dependent bases).} With $x,y$ as in the previous step put
$C=\sum_{l<x}\len{\Dg{ta^l}}$. For $n=xi+l$ with $l<x$, the previous step applied $i$ times gives
$\len{\Ds{ta^n}}=\len{\Ds{ta^l}}\le\len{\Dg{ta^l}}\le C$ and $\Dg{ta^n}=U\,0^{yi}$ with
$U=\Dg{ta^l}$. If $w$ has a nonzero letter $w_h$, an occurrence of $w$ starting at $s\ge\len U$
would put $w_h$ at position $s+h\ge\len U$, among the zeros; so $\occ(w,\Dg{ta^n})\le\len U\le C$,
for every $n$. This is part (b).
\end{proof}

\needspace{9\baselineskip}
\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Let $a,b\ge2$ be multiplicatively independent integers and let $t\ge1$ be an integer. Can the set $E$ of
\cref{thm:words} be chosen to contain every sufficiently large integer? More modestly, does every nonempty
word over $\{0,\dots,b-1\}$ occur in $\Dg{ta^n}$ for every sufficiently large $n$? For $t=1$ this
is the conjecture of Lagarias recalled in \cref{sec:intro}.
\item Let $a,b\ge2$ be multiplicatively independent integers and $w$ a nonempty word over
$\{0,\dots,b-1\}$. Is there a real number $\gamma>0$ such that $\occ(w,\Dg{a^n})\ge\gamma n$ for all
$n$ in a set of natural density one?
\item Under the hypotheses of \cref{thm:residues}, with the sequence $(\delta_m)$, $\delta_m\to0$,
fixed before the threshold $m_0$ is chosen, is there for every $\varepsilon>0$ an $m_0$ such that
\[
\sum_{J\le j<J+m}\frac1{1+F_j}\le m^{\varepsilon}
\]
for every $m\ge m_0$ and all $A,J,H,L$ as in \cref{thm:residues}?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{cor:arcs} they are declarations of the Lake project
\texttt{papers/P0103/lean} of \cite{li2026math}, which requires Mathlib and batch \texttt{B0232} of
\cite{clarelab2026math}, together with declarations of that batch; for
\cref{def:words,thm:words,thm:residues,thm:transfer} they are declarations of that Lake project and of batch
\texttt{B0232}; for all other numbered statements they are declarations of batch \texttt{B0232} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}}, and for \cref{prop:stationary} also
of Mathlib. The statements printed without a number after \cref{thm:words,thm:residues,cor:arcs}, in
the proofs of \cref{thm:words,thm:residues} and after the proof of \cref{thm:residues} have
declarations of that Lake project, together with declarations of batch \texttt{B0232}.

A path such as \texttt{B0232/Statements/Main.lean} denotes the file
\path{batches/B0232/B0232/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0232}, and the names in it are relative to the namespace \texttt{B0232}. A path such as
\texttt{P0103/Theorems.lean} denotes the file \path{papers/P0103/lean/P0103/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0103}. A path such as
\path{Mathlib/Analysis/Normed/Group/AddCircle.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0103/lean/lake-manifest.json}. The batch depends only on
Mathlib; its statements \texttt{R0630} and \texttt{R0631} take the hypothesis \hypS{} of
\cref{def:subspace} as the premise \path{Statements.ExternalTheorems}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:words}] \path{thm_words}, \path{Statements.WordsInLinearWindows}, \path{R0630}, \path{wordsInLinearWindows}, \path{exists_multiplier}, \path{strippedDigits_infix_digitsMSB}, \path{prescribedWords_of_residue_transfer}, \path{commonDensityOneSet_of_residue_transfer}, \path{exists_linear_strippedDigits}, \path{base_pow_dvd_pow_of_min}, \path{occurrences_append_replicate_le}, \path{strippedDigits_base_pow_mul}, \path{exists_pow_eq_pow_of_not_multIndep}, \path{necessityOfIndependence}, \path{commonDensityOneSet_of_prescribedWords}, \path{PrescribedWordsInLinearWindows}, \path{CommonDensityOneSet}, \path{NecessityOfIndependence}, in \path{P0103/Theorems.lean}, \path{B0232/Statements/Main.lean}, \path{B0232/Verify.lean}, \path{B0232/Words/Main.lean}, \path{B0232/Reduction/Main.lean}, \path{B0232/Words/StrippedLength.lean}, \path{B0232/Words/DependentBases.lean}, \path{B0232/Words/CommonSet.lean}, \path{B0232/Words/Properties.lean}
\item[\cref{def:words}] \path{Statements.digitsMSB}, \path{Statements.strippedDigits}, \path{Statements.occurrences}, \path{Statements.MultIndep}, \path{Statements.HasDensityOne}, \path{Statements.Exceptional}, \path{strippedDigits_length_add}, in \path{B0232/Statements/Main.lean}, \path{P0103/Words.lean}
\item[\cref{thm:transfer}] \path{thm_transfer}, \path{Statements.GrowthTransferToArcs}, \path{R0632}, \path{growthTransferToArcs}, \path{growthTransfer_small}, \path{rowCount}, \path{rate}, \path{rates}, \path{empirical}, \path{integral_empirical}, \path{testSet}, \path{RateSpace}, \path{rateShift}, \path{ratArc}, \path{fullSet}, \path{exists_ratArc_smul}, \path{rowCount_cover}, \path{rowCount_step_col}, \path{rowCount_step_row}, \path{rate_le_add_log}, \path{ae_fullSet_eq_univ}, \path{exists_torsion_of_finite}, in \path{P0103/Theorems.lean}, \path{B0232/Statements/Main.lean}, \path{B0232/Verify.lean}, \path{B0232/Transfer/Theorem.lean}, \path{B0232/Transfer/Rates.lean}, \path{B0232/Transfer/FullGrowth.lean}, \path{B0232/Transfer/Main.lean}, \path{B0232/Transfer/Abstract.lean}
\item[\cref{cor:arcs}] \path{cor_moving_arcs}, \path{exists_cell_subset}, \path{mk_mem_image_Ioo}, \path{thm_transfer}, \path{R0632}, \path{rowCount_mono}, in \path{P0103/Transfer.lean}, \path{P0103/Theorems.lean}, \path{B0232/Verify.lean}, \path{B0232/Transfer/Main.lean}
\item[\cref{prop:stationary}] \path{ae_eq_univ_of_stationary}, \path{ae_translates_mem}, \path{nsmul_mem_derivedSet}, \path{eq_zero_of_nsmul_eq_zero}, \path{nsmul_coe_div_eq}, \path{hitMeasurable_const}, \path{pow_mod_eq_one}, \path{multIndep_pow}, \path{HitMeasurable}, \path{measurableSet_exists_rel}, \path{hitMeasurable_inter}, \path{hitMeasurable_inter_vadd}, \path{diffSet}, \path{isClosed_diffSet}, \path{hitMeasurable_diffSet}, \path{hitMeasurable_piecewise}, \path{hitMeasurable_iInter}, \path{measurableSet_hit_open}, \path{exists_two_near}, \path{hitMeasurable_derivedSet}, \path{ballSeq}, \path{hitWeight}, \path{exists_ballSeq}, \path{ae_subset_of_hitWeight_le}, \path{Admissible}, \path{finInter}, \path{exists_lower_bound}, \path{exists_minimal}, \path{WeylUniform}, \path{weylUniform_fourier}, \path{weylUniform_of_mem_span}, \path{weylUniform_of_approx}, \path{weylUniform_continuous}, \path{weyl_closed_null}, \path{avoidSet}, \path{volume_avoidSet}, \path{volume_image_mk_eq_zero}, \path{phaseSet}, \path{volume_phaseSet}, \path{phaseImage}, \path{volume_phaseImage}, \path{mem_phaseImage}, \path{irrational_logb}, \path{exists_rep}, \path{exists_pow_mem_Ico}, \path{count_bad_le}, \path{dense_of_meets_arcs}, \path{ae_eq_univ_of_small_differences}, \path{AddCircle.ergodic_nsmul}, \path{span_fourier_closure_eq_top}, \path{MeasureTheory.addHaar_image_eq_zero_of_differentiableOn_of_addHaar_eq_zero}, \path{exists_maximal_of_chains_bounded}, in \path{B0232/Circle/Stationary.lean}, \path{B0232/Circle/RandomSet.lean}, \path{B0232/Circle/Minimal.lean}, \path{B0232/Circle/Weyl.lean}, \path{B0232/Circle/Phases.lean}, \path{B0232/Circle/SmallDifferences.lean}, \path{Mathlib/Dynamics/Ergodic/AddCircle.lean}, \path{Mathlib/Analysis/Fourier/AddCircle.lean}, \path{Mathlib/MeasureTheory/Function/Jacobian.lean}, \path{Mathlib/Order/Zorn.lean}
\item[\cref{def:regular}] \path{Statements.distZ}, \path{Statements.residueCount}, \path{Statements.Regular}, in \path{B0232/Statements/Main.lean}
\item[\cref{def:subspace}] \path{Statements.ExternalTheorems}, \path{Statements.ExternalTheorems.subspace}, in \path{B0232/Statements/Main.lean}
\item[\cref{thm:residues}] \path{thm_residues}, \path{Statements.ResidueCountMovingWindows}, \path{R0631}, \path{residueCountMovingWindows}, \path{exists_log_ge}, in \path{P0103/Theorems.lean}, \path{B0232/Statements/Main.lean}, \path{B0232/Verify.lean}, \path{B0232/Scales/MovingWindows.lean}
\item[\cref{lem:geometry}] \path{weightOf}, \path{sum_weightOf}, \path{weightOf_nonneg}, \path{weightOf_pos}, \path{weightOf_ne_of_multIndep}, \path{exists_int_eq_iff_padicValRat_nonneg}, \path{alphaP}, \path{distLog}, \path{primes_lattice_iff}, \path{IsSInteger}, \path{MemRegion}, \path{one_le_abs_mul_prod_padicNorm}, \path{memRegion_unique}, \path{memRegion_lattice_iff}, \path{leftEnd}, \path{rightEnd}, \path{OnSection}, \path{weightOf_eq_zero_of_notMem}, \path{Valid}, \path{lowEnd}, \path{highEnd}, \path{clipLen}, \path{IsInterior}, \path{slopeBound}, \path{memRegion_iff}, \path{clip_disjoint}, \path{boundary_of_not_interior}, \path{interior_clip}, \path{onSection_of_interior}, \path{valid_mono}, \path{clipLen_lipschitz}, \path{length_lipschitz}, in \path{B0232/Geometry/Setup.lean}, \path{B0232/Geometry/Regions.lean}, \path{B0232/Geometry/Product.lean}, \path{B0232/Geometry/Sections.lean}, \path{B0232/Geometry/Clip.lean}
\item[\cref{lem:rows}] \path{winLo}, \path{winHi}, \path{rowLen}, \path{candidates}, \path{mem_candidates}, \path{cellIndex}, \path{mem_cell_cellIndex}, \path{rowLen_pos_of_cell}, \path{sum_rowLen_le}, \path{length_le_sum_rowLen_add}, \path{truncMass}, \path{centre_eq_of_adjacent}, \path{card_covered_le}, \path{truncMass_one_le}, \path{rowLen_le_of_regular}, \path{centreAt}, \path{memRegion_round}, \path{eq_centreAt}, \path{cell_memRegion}, \path{sum_len_le_of_subset}, \path{sum_len_le_card_of_subset}, \path{len_le_sum_add_card}, in \path{B0232/Geometry/RowCount.lean}, \path{B0232/Geometry/RowBound.lean}, \path{B0232/Geometry/Product.lean}, \path{B0232/Geometry/Intervals.lean}
\item[\cref{prop:fixed-time}] \path{defect}, \path{defect_nonneg}, \path{interval_lemma}, \path{ProdCond}, \path{exists_uniform_relations}, \path{sections_disjoint_all}, \path{diffMatrix}, \path{extendZero}, \path{diffMatrix_det_ne_zero}, \path{exists_int_normal}, \path{liftNormal}, \path{not_prod_lt_low_dim}, \path{exists_relations}, \path{chain_bound}, \path{prodCond_of_sections}, \path{domination_false}, \path{sum_length_le_span}, \path{sum_ne_zero_of_dominant}, \path{sUnit_mul_sub_int}, \path{sUnit_product}, in \path{B0232/Geometry/Sections.lean}, \path{B0232/Subspace/IntervalMain.lean}, \path{B0232/Subspace/Relations.lean}, \path{B0232/Subspace/Forms.lean}, \path{B0232/Subspace/Chain.lean}, \path{B0232/Subspace/IntervalLemma.lean}, \path{B0232/Subspace/Lengths.lean}, \path{B0232/Subspace/Ultra.lean}, \path{B0232/Subspace/Unit.lean}
\item[\cref{lem:gaps}] \path{slope}, \path{crossTime}, \path{excTimes}, \path{slopeGap}, \path{excConst}, \path{card_excTimes_le}, \path{slope_ne_one}, \path{slopeGap_pos}, \path{slopeGap_le}, \path{exists_slope_ne}, \path{leftLine_eq}, \path{leftLine_sub}, \path{exists_exc_near}, \path{mem_c_of_not_b}, \path{continuous_leftEnd}, \path{onSection_near}, \path{leftEnd_eq_line_near}, \path{gap_regular}, \path{OnSection}, \path{defect}, \path{defect_nonneg}, \path{exists_leftEnd_eq}, \path{memRegion_of_onSection}, in \path{B0232/Geometry/Exceptional.lean}, \path{B0232/Geometry/Gaps.lean}, \path{B0232/Geometry/Sections.lean}, \path{B0232/Subspace/Relations.lean}
\item[\cref{prop:averages}] \path{near_small}, \path{excConst_nonneg}, \path{log_le_mul_eventually}, \path{near_small_numeric}, \path{excCount_pos}, \path{near_numeric}, \path{truncMass_band_step}, \path{truncMass_band_average}, \path{bands_sum_le}, \path{log_le_self_eventually}, \path{sum_shift_sub_le}, \path{entry_bound}, \path{sum_range_mul_eq}, \path{pieces_bound}, \path{rowTime}, \path{NearAt}, \path{excCount}, \path{rowTime_succ}, \path{rowLen_nonneg}, \path{rowLen_le}, \path{card_nearAt_le}, \path{entry_numeric}, \path{near_average}, \path{card_near_le}, \path{sum_gaps_le}, \path{card_boundary_le}, \path{IsRegularAt}, \path{card_listed_le}, \path{gap_row_bound}, in \path{B0232/Scales/NearSmall.lean}, \path{B0232/Scales/BandAverage.lean}, \path{B0232/Scales/Bands.lean}, \path{B0232/Scales/EntryTimes.lean}, \path{B0232/Scales/Pieces.lean}, \path{B0232/Scales/Window.lean}, \path{B0232/Geometry/Exceptional.lean}, \path{B0232/Geometry/GapCount.lean}, \path{B0232/Scales/GapRow.lean}
\item[\cref{lem:group-hull}] \path{group_bound_pointwise}, \path{card_mul_le_sum_sub_sup}, \path{strictly_between}, \path{sum_two_families_le}, \path{card_cells_le}, in \path{B0232/Scales/GroupBound.lean}, \path{B0232/Scales/FixedTime.lean}, \path{B0232/Geometry/Cells.lean}
\item[\cref{prop:log-loss}] \path{sum_log_le}, \path{scale_sum_le}, \path{tau_window_le}, \path{final_numeric}, \path{numeric_exp_bound}, \path{log_mul_pow_le}, \path{cast_lt_two_pow}, \path{le_two_pow_of_ceil_le}, \path{window_log_sum}, \path{log_div_mass_le}, \path{sum_Ico_sub_eq}, \path{bad_block_le}, \path{bad_sum_le}, \path{good_average}, \path{row_decomp}, \path{card_boundary_le}, \path{truncMass}, \path{candidates}, \path{rowLen}, in \path{B0232/Scales/Assembly.lean}, \path{B0232/Scales/WindowSum.lean}, \path{B0232/Scales/RowLog.lean}, \path{B0232/Scales/BadBlocks.lean}, \path{B0232/Scales/GoodAverage.lean}, \path{B0232/Scales/RowDecomp.lean}, \path{B0232/Geometry/GapCount.lean}, \path{B0232/Geometry/RowBound.lean}, \path{B0232/Geometry/RowCount.lean}
\item[\cref{prop:power-tests}] \path{arc_counts_of_residueCount}, \path{powerPoint}, \path{norm_zsmul_powerPoint}, \path{eventually_rpow_le}, \path{regular_of_noLongConstantBlocks}, \path{exists_seq_tendsto_zero}, \path{NoLongConstantBlocks}, \path{noLongConstantBlocks}, \path{exists_pos_le_abs}, \path{ratio_eq_of_ne_top}, \path{primeFactors_pow_subset}, \path{prod_padicNorm_mul_pow_le}, \path{prod_padicNorm_le_of_dvd}, \path{pow_eq_exp}, \path{prod_padicNorm_prime}, \path{prod_padicNorm_nat}, \path{digits_length_mono}, \path{residueCountMovingWindows}, in \path{B0232/Reduction/Arrays.lean}, \path{B0232/Reduction/Regular.lean}, \path{B0232/Words/Properties.lean}, \path{B0232/Subspace/NoLongBlocks.lean}, \path{B0232/Adelic/ProductFormula.lean}, \path{B0232/Words/Circle.lean}, \path{B0232/Scales/MovingWindows.lean}
\item[\cref{prop:missing-prime}] \path{hasDensityZero_excPow}, \path{hasDensityZero_excPow_small}, \path{hasDensityZero_of_subset}, \path{badRows}, \path{mem_badRows}, \path{eventually_rpow_le_rpow}, \path{ExcPow}, \path{excPow_mono}, \path{segLen}, \path{segStart}, \path{powerPoint_succ_row}, \path{powerPoint_succ_col}, \path{lt_mul_digits_length}, \path{segLen_le}, \path{segLen_ge}, \path{eventually_segLen}, \path{tendsto_bad_rows}, \path{hasDensityZero_of_blocks}, \path{card_filter_Ico_pow_le}, \path{HasDensityZero}, \path{digits_length_mono}, \path{digits_length_mul_le}, \path{digits_length_pow_le}, \path{window_digitsMSB}, \path{div_mod_eq_of_mem_arc}, \path{occurrences_eq_card}, \path{card_le_occurrences}, \path{arc_counts_of_residueCount}, \path{residueCountMovingWindows}, \path{growthTransferToArcs}, in \path{B0232/Reduction/Counting.lean}, \path{B0232/Reduction/PowersOfC.lean}, \path{B0232/Reduction/Blocks.lean}, \path{B0232/Words/Density.lean}, \path{B0232/Words/Circle.lean}, \path{B0232/Reduction/Arrays.lean}, \path{B0232/Scales/MovingWindows.lean}, \path{B0232/Transfer/Theorem.lean}
\item[\cref{lem:diagonal}] \path{HasDensityZero}, \path{hasDensityOne_of_hasDensityZero}, \path{exists_hasDensityOne_eventually_notMem}, in \path{B0232/Words/Density.lean}
\end{itemize}
\end{small}

\end{document}